\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,enumitem,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true,pdflang={en}]{hyperref}
\newcommand{\namedref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{introproposition}[introtheorem]{Proposition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\W}{\mathrm W}
\newcommand{\ord}{\operatorname{ord}}

\allowdisplaybreaks[3]
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 16, 2026}
\title[Power tests and mixed orders for Witt forms]{Sharp power tests and mixed orders\\ for Witt auxiliary forms}
\hypersetup{pdftitle={Sharp power tests and mixed orders for Witt auxiliary forms},bookmarksdepth=2}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
We study homogeneous forms of weight $D$ in two length-three Witt vectors
in odd characteristic $p$. Suppose the first vector has directional order at
least $t$ and replacing it by $G^eZ$ gives order at least $(e-1)t$ in
the base of $G$ for $2\le e\le k$, where $1\le k\le p-2$.
These tests imply every higher power if $kt\le(2k^2-k-1)p^2$ or
$D<(2k-1)p^2$. For forms invariant under simultaneous principal units,
the weight range extends to $D<(4k-1)p^2$. Each threshold is sharp.
We compute the dimensions for opposite directions and separate two
corrections to a pairwise estimate in three directions. At $p=7$ and
$(D,t)=(300,122)$, exact elimination gives corrections $17$ and $37$
to the estimate $-32$. The resulting $22$-dimensional invariant space
vanishes on two affine lines of normalized ordinary targets.
In length two we find the first fibre degree giving a strict limiting
gain for three prescribed slopes, with or without prescribed evaluation.
For exponents $(3,3,4)$ this degree is $50$. We exhibit different
laws of powers in the three charts for which length three succeeds
and length two cannot. A differential resultant bounds the growth
of the optimal score across lengths.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
In the local interpolation problem for the $abc$ method one seeks
a polynomial vanishing to prescribed orders along two inputs and
their sum. Replacing an input by a high power times a new vector
introduces linear equations for every exponent. Which exponents
can still supply independent equations? How do the conditions
interact across directions?

In length three Pineda Montoya \cite[Section~19.1, pp.~79--82,
Lemma~19.2 and Proposition~19.3]{PM} reduces power tests for
invariant forms to multiplicities at points of the prime field.
This gives a complete list up to $p-1$. Here the degree needed to
accommodate a missing root bounds how early that list can stop.
The argument also applies to arbitrary forms after separating the
monomials of the second vector. In that case one loses a regularity
condition from the opposite direction. We quantify the difference
and exhibit forms attaining both boundaries.

For three directions a pair of intersections gives an elementary
lower bound for the simultaneous kernel. Whether pairwise compatible
residues admit a common lift is a classical question about distributivity
\cite[Theorem~2, p.~4, and Corollary~5, p.~8]{Maszczyk}.
The distinction between compatible constants and liftable constants
in Barritz \cite[Section~1, p.~2]{Barritz} suggests separating a
lifting obstruction from another contribution to the rank.
Here the residues run over entire quotient spaces. The calculation
uses elementary linear algebra and requires no estimates for
Eisenstein polynomials. We check the two contributions on explicit
systems and evaluate the resulting forms at ordinary points.

\subsection{Objects and conventions}
Fix a prime $p$, a field $K$ of characteristic $p$ and an integer
$s\ge2$. Write $\W_s(K)$ for the ring of length-$s$ $p$-typical Witt
vectors $X=(X_0,\ldots,X_{s-1})$. The base is $X_0$. Addition,
subtraction and multiplication use the integral polynomials that
perform these operations componentwise on the ghosts
\[
 \mathfrak w_j(X)=\sum_{i=0}^j p^i X_i^{p^{j-i}}\qquad(0\le j<s),
\]
followed by reduction to $K$. We derive the polynomials recursively
in Section~\ref{sec:ghost}, following
\cite[Theorem~5.2 and Section~5.6, pp.~10--11]{Haz}.
Write $[z]=(z,0,\ldots,0)$ and $\mathbf1=[1]$. A principal unit has
base $1$. All identities in indeterminate vectors are polynomial
identities, including over a finite field.

Give slot $i$ weight $p^i$. For an integer $D\ge0$ write
$\mathcal H_D$ for the $K$-space of homogeneous polynomials of
weight $D$ in two vectors $X,Y$. Its invariant subspace
$\mathcal I_D$ consists of forms satisfying
\[
             F(UX,UY)=F(X,Y)
\]
for a principal unit $U$ with independent positive slots.
A chart is an ordered pair obtained by an invertible linear change
over $\W_s(K)$. We express the form in that pair and call its first
vector the moving vector. For example, writing $S=X+Y$, the chart
$(S,Y)$ uses $F(S-Y,Y)$. Chart changes preserve $\mathcal H_D$ and
$\mathcal I_D$ by Lemma~\ref{lem:ghost}.

In the chart $(X,Y)$ let $\ord_X F$ be the smallest weight of
the $X$ part of a monomial with nonzero coefficient. Fix an integer
$t\ge0$. For independent vectors $G,Z,Y$ let $\ord_{G_0}$ denote
the least exponent of $G_0$ present, with both orders of zero equal
to $+\infty$. The forward requirements are
\begin{equation}\label{eq:fwd}
 \ord_X F\ge t,\qquad
 v_e(F):=\ord_{G_0}F(G^e Z,Y)\ge(e-1)t\qquad(e\ge2).
\end{equation}
The reverse requirements exchange $X$ and $Y$. The order is always
required, even when the list of powers is empty.

\subsection{Main results}
In the first two results $s=3$, $p$ is odd and $P=p^2$.

\begin{introtheorem}[Sharp truncation]\label{main:short}
Let $1\le k\le p-2$ be an integer and let $F\in\mathcal H_D$ satisfy
the order and all forward tests in \eqref{eq:fwd} with $2\le e\le k$.
Define
\[
  M_k=(2k-1)P,\qquad L_k=(4k-1)P,\qquad H_k=(2k^2-k-1)P.
\]
Every forward test $e\ge2$ follows if at least one of the
following conditions holds.
\[
 kt\le H_k,\qquad D<M_k,\qquad
        (F\in\mathcal I_D\ \text{and}\ D<L_k).
\]
At $t=\lfloor H_k/k\rfloor+1$ the test at $k+1$ can fail
for a form in $\mathcal H_{M_k}$ and for an invariant form in
$\mathcal I_{L_k}$. The latter example satisfies every reverse
requirement. For $k=p-1$ the implication holds for all forms at
every weight and order.
\end{introtheorem}
The \hyperref[proof:short]{proof} works separately in each chart.
For $p\ge5$ the square suffices on $\mathcal I_D$ when $D<7p^2$
or $2t\le5p^2$. For $p=3$ it suffices at every weight.
The sharpness examples do not require the sum chart.

For integers $e\ge1$ prime to $p$ put $d_e=(e-1)/(2e)\in\F_p$.
For a finite set $J$ of integers $\ge2$, write
$J^*=\{e\in J\cup\{1\}:p\nmid e\}$. For integers $m\ge t$ and $\ell\ge0$
put $w=p\ell$, $n=\lfloor\ell/(2p)\rfloor$ and
\[
 R_a(m,\ell,J)=
 \max\left(\{0\}\cup
 \left\{\left\lceil\frac{w-t-e(m-t)}{P}\right\rceil:
              e\in J^*,\ d_e=a\right\}\right)
             \qquad(a\in\F_p).
\]
Set $[r]_+=\max(0,r)$ and
\[
 h_m(J)=\sum_{\ell=0}^{\lfloor 2m/p\rfloor}
          \left[1+n-\sum_{a\in\F_p}R_a(m,\ell,J)\right]_+ .
\]
Here $n$ varies with $\ell$. An empty sum is zero.
\begin{introtheorem}[Opposite directions]\label{main:opposite}
Impose both orders at least $t$ and take finite forward and reverse
power lists $J_X,J_Y$ respectively. The dimensions of the resulting
subspaces in $\mathcal H_D$ and $\mathcal I_D$, respectively, are
\begin{align*}
 &\sum_{m=t}^{D-t} h_m(J_X)h_{D-m}(J_Y),\\
 &\sum_{m=t}^{D-t}\sum_{\ell=0}^{\lfloor 2D/(3p)\rfloor}
 \left[1+n-\sum_{a\in\F_p}
 \max\{R_a(m,\ell,J_X),R_{1-a}(D-m,\ell,J_Y)\}\right]_+ .
\end{align*}
An unrestricted list of powers may be replaced by $\{2,\ldots,p-1\}$.
\end{introtheorem}
The \hyperref[proof:opposite]{proof} distinguishes independent
polynomials in the two inputs from a single polynomial acted on
by inversion, which pairs $a$ with $1-a$.

Let $A,B,C$ be subspaces of a finite-dimensional vector space $E$
over a field. Define
\begin{align*}
 \beta &= \dim(A\cap B)+\dim(A\cap C)-\dim A,\\
 \gamma&=\dim(A+B+C)-\dim(B+C),\\
 \eta&=\dim\bigl(((A+B)\cap(A+C))/(A+(B\cap C))\bigr).
\end{align*}
The denominator in the last expression lies in both sums.
\begin{introproposition}[Three kernels]\label{main:three}
For every such triple in any characteristic,
\[
 \dim(A\cap B\cap C)=\beta+\gamma+\eta,\qquad
             \gamma\ge0,\quad\eta\ge0.
\]
Moreover $\eta$ is the dimension of the space of pairwise
compatible residues in $E/A,E/B,E/C$ modulo common lifts.
Compatibility means that each pair has a common representative,
and a common lift represents all three residues at once.
\end{introproposition}
The \hyperref[proof:three]{proof} gives presentations using both sums
and intersections. These give different elimination tests for the
same number.

Call a target ordinary if $X_0Y_0(X_0+Y_0)\ne0$. For invariants,
a normalized ordinary target is
\[
             Y=\mathbf1,\qquad X=[x](1,u,v),\qquad x\ne0,-1.
\]
A space detects a target if some member takes a nonzero value there.
\begin{introproposition}[Three exact systems]\label{main:finite}
Let $K=\F_7$, $s=3$, and impose the three orders at least $t$ in
$(X,Y),(Y,X),(S,Y)$ on $\mathcal I_D$ to obtain $E$.
Let $A,B,C$ be the subspaces of $E$ satisfying all powers in the
respective charts. For $\mathcal T=A\cap B\cap C$, exact computation gives
\[
\begin{array}{c|rrrrr}
(D,t)&\dim E&\beta&\gamma&\eta&\dim\mathcal T\\\hline
(261,106)&105&0&18&4&22\\
(274,111)&150&-6&15&25&34\\
(300,122)&159&-32&17&37&22
\end{array}
\]
In each case the normalized ordinary $\F_7$-targets missed by $\mathcal T$
are exactly
\[
      \{(x,u,v):x\in\{2,4\},\ u=0,\ v\in\F_7\}.
\]
In each case one form detects all the other $231$ targets
simultaneously. Both assertions persist if $x,u$ remain in $\F_7$
and $v$ varies freely in any extension field.
\end{introproposition}
The \hyperref[proof:finite]{proof} enumerates all normalized
prime-field targets. The geometric assertion follows by interpolation.
No classification of additional geometric zeros is claimed.

\subsection{Fibre degree, mixed powers and varying length}
We use three charts. Index $(X,Y)$, $(Y,X)$ and $(X+Y,Y)$ by $i=0,1,2$ respectively. Write
$F_i(U,V)$ for the form in those coordinates. For each positive
integer $e$ prime to $p$ the slope $\lambda=1-1/e$ denotes the
normalized order
\[
 \mu_{i,\lambda}(F)=\frac1e\ord_{G_0}F_i(G^e Z,V).
\]
At $\lambda=1$ use $\mu_{i,1}(F)=\ord_U F_i$.
Choose a finitely supported probability law on these slopes in each
chart. Each expectation below is over its own law.
For a nonzero form of weight $D>0$ put
\[
 \mathcal S(F)=\sum_{i=0}^2\mathbb E\,\mu_{i,\lambda_i}(F),\quad
 \mathcal P_s=\sup_{D>0,\;0\ne F\in\mathcal H_D}\frac{\mathcal S(F)}D,\quad
 L_*=\sum_{i=0}^2\mathbb E\,\lambda_i .
\]
Use the same definitions at length one, where Witt operations are
field operations. The power normalization by $e$ is specific to the
score. The tests in \eqref{eq:fwd} use the undivided order.

At length two invariants are polynomials in $X_0,Y_0$ and
$L=Y_0^p X_1-X_0^pY_1$. Call the degree in $L$ the fibre degree.
For a fixed cap $N$ denote the invariant supremum restricted to
fibre degree at most $N$ by $P_N$. Let $P_N^{\rm pt}$ denote the
same optimum with prescribed evaluation. One chooses a common weight
and common lower bounds on the orders attaining the stated score.
For each ordinary point one may use a different form of this weight
satisfying those bounds and nonzero at that point.
The form is over the ground field and points may be over an extension.

\begin{introtheorem}[First strict gain in fibre degree]\label{main:fibre}
Fix one slope $\lambda_i$ per chart, each equal to $1$ or $1-1/e_i$
with fixed positive integer $e_i$. Let
$\Lambda=\sum_i\lambda_i>2$. For every fixed integer $N\ge1$,
as $p$ tends to infinity through primes, both $P_N$ and
$P_N^{\rm pt}$ have the same limit, denoted by $\Gamma_N$. Then
\[
 \Gamma_N>\frac{2\Lambda}{2+\Lambda}
 \quad\Longleftrightarrow\quad N>\frac{\Lambda+2}{\Lambda-2}.
\]
For $(e_0,e_1,e_2)=(3,3,4)$ the first strict gain occurs at
\[
 N=50,\qquad \Gamma_{50}=\frac{2499}{2449}
                            =\frac{50}{49}+\frac1{120001}.
\]
\end{introtheorem}
Theorem~\ref{thm:fibmix} gives the general finite-law optimization.
Corollaries~\ref{cor:fibfirst} and~\ref{cor:fib334} prove the sharp
transition and a finite-weight construction.

\begin{introcorollary}[Separation of lengths]\label{main:mixed}
For primes $p\ge3077$, let the probability of $e=6$ in charts
$0,1,2$ be $14/200,142/200,199/200$, respectively.
Put the remaining mass at $e=2$ in each chart. Then
\[
                    \mathcal P_2=1<\mathcal P_3 .
\]
In length three a score strictly exceeding one is attained by an
invariant at every sufficiently large $D/p^2$, uniformly in $p$.
\end{introcorollary}
The proof uses the convex test of Theorem~\ref{thm:convex}
and the explicit calculation in Example~\ref{ex:unequal}.

\begin{introtheorem}[Differential descent]\label{main:desc}
Over an algebraically closed ground field of characteristic $p>0$,
fix the three laws independently of the length. For $L_*\ge2$ and
every integer $s\ge2$,
\[
 \mathcal P_1=1,\qquad
 \mathcal P_s\le
 \left(1-\frac1s+\frac1{2sp^{s-1}}\right)\mathcal P_{s-1}
       +\frac{L_*}{2s}.
\]
\end{introtheorem}
Theorem~\ref{thm:differential-descent} proves the recurrence by
eliminating the last quotient slot. It uses the public fibre-degree
bound of \cite[Corollary~40.4, proof, p.~155]{PM}. The scores
compare formal distributions, with no assumption that these come
from prime factorizations of an integer triple.

\subsection{Consequences and a symmetry test}
\begin{introcorollary}[A common law and a length obstruction]\label{main:restored}
Work over an algebraically closed field. Give $7$ mass $t$ and $2$
mass $1-t$ in each chart, where $0\le t\le1$ and $p>7$. Then
$t>2/3$ implies $\mathcal P_3>1$. If $t<\sqrt{7/15}$ and
$p\ge M/(4-2M)$, where $M=3/2+15t^2/14$, then $\mathcal P_2=1$.
In particular the strict interval between these thresholds gives
separation for all sufficiently large primes.

For a different law, give $6$ mass $88/125$ and $2$ the remaining
mass in each chart. If $p\ge229$ and $\mathcal P_s\ge1+1/s$,
then $s\ge12$.
\end{introcorollary}
The two claims follow from Corollaries~\ref{cor:common-seven}
and~\ref{cor:length-obstruction}, respectively. For identical
directional and power tests across charts, Proposition~\ref{prop:cyclic}
also reduces nonvanishing to one chart on a suitable eigenspace
of $F(X,Y)\mapsto F(Y,-X-Y)$. The dimension statement changes
in characteristic three.

\section{Proof strategy and dependencies}\label{sec:strategy}
We first bound the weight in a normalized principal unit after a
power substitution. At length three a shear turns this bound into
an order of vanishing at one point. Failure at a late exponent
forces the presence of enough earlier roots to give a lower bound
for the weight. We then treat the sum chart by changing variables
on a basis already adapted to both coordinate orders. Finally we
compute the two corrections and evaluate a basis of the common kernel.
Figure~\ref{fig:flow} separates the arguments for the general theorems
from the finite calculation.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[
 box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,
  text width=39mm,font=\small,minimum height=11mm},
 main/.style={box,very thick,fill=black!6},
 prior/.style={box,dashed,draw=citeblue},
 arr/.style={-{Stealth[length=2mm]},thick}]
\node[prior] (h) at (5,0) {Ghost recursion\\\cite[Theorem~5.2]{Haz}};
\node[box] (g) at (5,-1.75) {Witt operations\\Lemma~\ref{lem:ghost}};
\node[prior] (p) at (0,-3.5) {One chart\\\cite[Section~19.1]{PM}};
\node[box] (u) at (5,-3.5) {Moving weight\\Lemma~\ref{lem:move}};
\node[box] (b) at (0,-5.25) {Roots\\Lemma~\ref{lem:block}};
\node[main] (a) at (0,-7) {Sharp cutoffs\\Theorem~\ref{main:short}};
\node[main] (o) at (0,-8.75) {Opposite charts\\Theorem~\ref{main:opposite}};
\node[prior] (pr) at (10,-1.75) {Chart algorithm\\\cite[Section~41]{PM}};
\node[box] (m) at (10,-3.5) {Three matrices\\Section~\ref{sec:matrix}};
\node[box] (v) at (10,-5.25) {Exact elimination\\Section~\ref{sec:exact}};
\node[main] (c) at (5,-8.75) {Three kernels\\Proposition~\ref{main:three}};
\node[main] (d) at (5,-7) {Ranks and targets\\Proposition~\ref{main:finite}};
\node[box] (cy) at (0,-1.75) {Equal profiles\\Prop.~\ref{prop:cyclic}};
\draw[arr] (g)--(cy);
\draw[arr] (h)--(g);
\draw[arr] (g)--(u);
\draw[arr] (p)--(b);
\draw[arr] (u)|-(b);
\draw[arr] (b)--(a);
\draw[arr] (b.west)--++(-.32,0)|-(o.west);
\draw[arr] (a)--(o);
\draw[arr] (u)--(m);
\draw[arr] (pr)--(m);
\draw[arr] (m)--(v);
\draw[arr] (v)|-(d);
\draw[arr] (a)--(d);
\draw[arr] (c)--(d);
\end{tikzpicture}
\caption{Arrows run from inputs to conclusions. Thin borders mark
intermediate steps, heavy borders mark the main results and dashed
blue borders identify prior methods derived here. The second construction in Section~\ref{sec:second} uses both
Theorems~\ref{main:short} and~\ref{main:opposite} to check the finite results
at $p=7$, $s=3$ and $D<343$.}\label{fig:flow}
\end{figure}

\subsection{The three score arguments}
In length two a differential operator preserves the three
filtrations. Its iterates bound the available orders and also
produce forms nonzero at prescribed points. At length three the
same score is approached by allocating different multiplicities
to individual roots. In arbitrary length we descend a resultant
and keep track of the loss at each slope.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  b/.style={draw=black!65,rounded corners=2pt,align=center,font=\small,
            inner sep=4pt,text width=40mm,minimum height=12mm},
  src/.style={b,draw=citeblue,dashed},
  key/.style={b,draw=black!70,thick,fill=black!5},
  a/.style={->,thin},ex/.style={->,dashed,citeblue},ma/.style={->,thick,black!65}]
\node[src] (der) at (-5,0) {Weighted orders\\\cite[Section~46]{PM}};
\node[b] (blocks) at (0,0) {Root conditions\\Lemma~\ref{lem:block}};
\node[src] (fiber) at (5,0) {Fibre bound\\\cite[Cor.~40.4]{PM}};
\node[b] (det) at (-5,-2) {Determinant\\Lemma~\ref{lem:fibdet}};
\node[b] (mix) at (0,-2) {Convex test\\Theorem~\ref{thm:convex}};
\node[b] (res) at (5,-2) {Resultant\\Theorem~\ref{thm:differential-descent}};
\node[b] (sort) at (-5,-4) {Lemma~\ref{lem:fibrank}\\Theorem~\ref{thm:fibmix}};
\node[b] (examp) at (0,-4) {Cor.~\ref{cor:mixtures}\\Example and corollary\\\ref{ex:unequal}, \ref{cor:common-seven}};
\node[key] (th1) at (-5,-6) {Theorem~\ref{main:fibre}\\Cors.~\ref{cor:fibfirst}, \ref{cor:fib334}};
\node[key] (th2) at (0,-6) {Corollaries~\ref{main:mixed}, \ref{main:restored}\\Separation};
\node[key] (th3) at (5,-6) {Theorem~\ref{main:desc}\\Cor.~\ref{cor:length-obstruction}};
\draw[ex] (der)--(det);
\draw[ex] (der.east)--(-2.5,0) |- (examp.west);
\draw[a] (blocks)--(mix);
\draw[ex] (fiber)--(res);
\draw[a] (det)--(sort);
\draw[a] (mix)--(examp);
\draw[ma] (sort)--(th1);
\draw[ma] (examp)--(th2);
\draw[ma] (res)--(th3);
\end{tikzpicture}
\end{center}
The three columns distinguish an asymptotic optimum, an existence
result and an upper bound. In particular, the descent argument does
not require the finite elimination calculations in characteristic
seven.

\section{Normalization and power tests}\label{sec:ghost}
We work at arbitrary length in this section. Write $N=p^{s-1}$.
\begin{lemma}[Integral operations and principal units]\label{lem:ghost}
The ghost prescription defines integral polynomials. After reduction
to characteristic $p$, every principal unit satisfies $U^N=\mathbf1$.
The $j$th slot of $[z]X$ equals $z^{p^j}X_j$. Chart changes preserve
homogeneity and invariance. Translation $U\mapsto UV$ by a fixed
principal unit preserves the filtration by weighted degree in the
positive slots of $U$ in both directions.
\end{lemma}
\begin{proof}
Work first in an integral polynomial ring over $\Z$.
Let $\phi$ fix integers and raise all variables to the $p$th power.
Every input ghost satisfies
$\mathfrak w_j(X)-\phi(\mathfrak w_{j-1}(X))=p^j X_j$ for $j\ge1$.
The same congruence modulo $p^j$ holds for the sequence $b_j$
obtained by adding, subtracting or multiplying two ghost sequences.
Set $c_0=b_0$ and solve successively for
\begin{equation}\label{eq:rec}
 c_j=p^{-j}\left(b_j-\sum_{i=0}^{j-1}p^i c_i^{p^{j-i}}\right).
\end{equation}
Suppose $c_i$ is integral for $i<j$. By Frobenius modulo $p$,
$\phi(c_i)\equiv c_i^p\bmod p$. If two integral polynomials differ
by a multiple of $p^h$ for $h\ge1$, their $p$th powers differ by
a multiple of $p^{h+1}$, since the linear binomial term gains a
factor $p$ and the others contain $p^{2h}$. Iterating gives
\[
 p^i\phi(c_i)^{p^{j-1-i}}\equiv p^i c_i^{p^{j-i}}\pmod {p^j}.
\]
Summing proves that the numerator in \eqref{eq:rec} is divisible
by $p^j$. This is the integrality argument of
\cite[Section~5.6]{Haz}. Over the rationals triangularity identifies
the operations with componentwise operations, so every ring identity
holds as a polynomial identity over $\Z$ and survives reduction.

For a principal unit with integral indeterminate slots,
$\mathfrak w_j(U)\equiv1\bmod p$. The same binomial observation
gives $\mathfrak w_j(U)^N\equiv1\bmod p^s$.
Slot zero of $U^N$ is $1$. Suppose its positive slots below $j$
vanish modulo $p$. In \eqref{eq:rec}, for $1\le i<j$ their terms
are divisible by $p^{i+p^{j-i}}$, hence by $p^{j+1}$ since
$p^r\ge r+1$ for $r\ge1$. The numerator is therefore divisible
by $p^{j+1}$, proving the claim inductively. In particular
$U^{-1}=U^{N-1}$ as a polynomial operation.

Scaling slot $j$ by $z^{p^j}$ scales ghost $j$ by $z^{p^j}$,
precisely the ghost of $[z]$. Uniqueness in \eqref{eq:rec} proves
the claimed scaling rule. Each additive output slot $j$ is homogeneous
of weight $p^j$ jointly in its inputs by \eqref{eq:rec}. In a product
it has that weight separately in each input. Thus linear changes
preserve total weight and commute with scalar multiplication.
On setting the moving base equal to $1$ in a product, the resulting
weight in the moving slots can only decrease. Applying this argument
also to the inverse translation proves preservation of the filtration.
\end{proof}

\subsection{Keeping the moving weight}
For a polynomial in the positive slots of $U$, write $\deg_U$
for its largest weight, treating the other variables as coefficients
and assigning degree $-\infty$ to zero. For $F\in\mathcal H_D$ set
\[
            F([x]U,Y)=\sum_{m=0}^D x^m f_m(U,Y).
\]
Each $f_m$ has $\deg_U f_m\le m$ and is homogeneous of weight $D-m$
in $Y$. Conversely these conditions suffice. A monomial of weight
$b$ in $U$ simply acquires the factor $X_0^{m-b}$ on replacing
$U_i$ by $X_i/X_0^{p^i}$ and $x$ by $X_0$. The distinct exponents
of $x$ separate the moving weights, so the order condition says
$f_m=0$ for $m<t$.

\begin{lemma}[Moving-weight test]\label{lem:move}
Suppose $\ord_X F\ge t$. For $e\ge2$ the power test in
\eqref{eq:fwd} is equivalent to
\begin{equation}\label{eq:move}
      \deg_U f_m(U^e V,Y)\le t+e(m-t)\qquad(t\le m\le D)
\end{equation}
with $V$ an independent principal unit. For $p\nmid e$ it suffices
to take $V=\mathbf1$. For every $s$ all powers reduce to $2\le e<N$.
\end{lemma}
\begin{proof}
Write $g=G_0$ and $z=Z_0$. On inverting $gz$ put
$U=[g]^{-1}G$ and $V=[z]^{-1}Z$. We then have
\[
        F(G^eZ,Y)=\sum_m g^{em} z^m f_m(U^eV,Y).
\]
Replacing $U_i$ by $G_i/g^{p^i}$ gives $g^{em-b}$ for a monomial
of $U$-weight $b$. For a fixed monomial of the positive $G$-slots,
two different $m$ give different exponents of $g$.
The change from $Z$ to $(z,V)$ is invertible for $z\ne0$ and is
independent of $g$. Thus no nonzero coefficient in this calculation
is lost. The least exponent in the Laurent expansion is the ordinary
divisibility order because the original expression is a polynomial.
Now $em-b\ge(e-1)t$ is exactly \eqref{eq:move}.

If $p\nmid e$ choose a positive integer $a$ with $ea\equiv1\bmod N$.
Lemma~\ref{lem:ghost} gives $U^eV=(UV^a)^e$. Translation by $V^a$
and its inverse preserve the filtration, so that taking $V=\mathbf1$
has the same degree bound. For general $e$, the output depends
only on $e\bmod N$. The cutoff $t+e(m-t)$ is nondecreasing in $e$
since $m\ge t$. In classes $0,1\bmod N$ the outputs have degree
at most $0,m$ respectively by Lemma~\ref{lem:ghost}, and the cutoff
is at least $m$. Every other class is covered by its least positive
representative.
\end{proof}

\subsection{Invariant representatives}
For $F\in\mathcal I_D$ invert $Y_0=y$. Factoring $Y=[y]V_Y$
with $V_Y$ principal and acting by $V_Y^{-1}$ gives
\begin{equation}\label{eq:norm}
 F(X,Y)=F([y](X/Y),[y])=y^D F(X/Y,\mathbf1).
\end{equation}
Here division uses Witt multiplication by the inverse. It exists
by Lemma~\ref{lem:ghost} and $[y]^{-1}=[y^{-1}]$.
After also inverting $X_0$, write $X/Y=[x]U$, with $x=X_0/y$.
For the invariant calculation abbreviate $f_m(U,\mathbf1)$ to $f_m(U)$.
Put $W=U^{-1}$ and $f_m^\vee(W)=f_m(W^{-1})$. Then
\begin{equation}\label{eq:bis}
  F(X,Y)=y^D\sum_m x^m f_m(U)
        = X_0^D\sum_m (x^{-1})^{D-m} f_m^\vee(W).
\end{equation}
Indeed $Y/X=[x^{-1}]W$ and $f_m^\vee(W)=f_m(U)$, while
$X_0^D(x^{-1})^{D-m}=y^Dx^m$.
An arbitrary collection $f_m$ gives a polynomial if and only if
\begin{equation}\label{eq:reg}
        \deg_U f_m(U)\le m,\qquad
        \deg_U f_m(U^{-1})\le D-m .
\end{equation}
Indeed necessity follows by setting the fixed vector to $\mathbf1$
in each chart. Conversely the two bounds make the respective
expressions in \eqref{eq:bis} regular after inverting only $Y_0$
or only $X_0$, using the monomial reconstruction above.
A reduced denominator would have to divide powers of both relatively
prime variables, hence is constant. Simultaneous multiplication by a
principal unit fixes the quotient and both bases. Simultaneous
scaling by $[z]$ fixes the quotient and multiplies the expression by
$z^D$. These rational identities imply the corresponding polynomial
identities and prove invariance and homogeneity.

For order and power tests, normalizing by $Y$ preserves $X$-weight
because multiplication by $Y^{-1}$ and its inverse do so over the
function field of $Y$. In the power test it replaces $Z$ by $Z/Y$,
an invertible change independent of $G$. Consequently
Lemma~\ref{lem:move} applies to the normalized polynomials alone.
The same normalization preserves nonvanishing at every ordinary
target since $y^D\ne0$.

\section{Length three and root multiplicities}\label{sec:short}
In this section $s=3$ and $p$ is odd. In the unrestricted space
treat each monomial of $Y$ separately in $f_m(U,Y)$, since the
coefficient extraction in \eqref{eq:move} commutes with that
separation. In the invariant space use $f_m(U)$ from \eqref{eq:bis}.
In either case denote the polynomial under consideration by
$f(u,v)$ where $U=(1,u,v)$. Group its monomials $u^iv^j$ by
$\ell=i+2pj$. For each $\ell$ this gives a block
\begin{equation}\label{eq:block}
     u^\ell Q(v/u^{2p}),\qquad
     Q(T)=\sum_{j=0}^n q_j T^j,\qquad n=\lfloor\ell/(2p)\rfloor.
\end{equation}
The expression is polynomial even at $u=0$, since
$\ell-2pj\ge0$. For a nonzero $Q$ let $\nu_a(Q)$ be the largest
integer $r$ for which $(T-a)^r$ divides $Q$.

\begin{lemma}[Roots of a block]\label{lem:block}
With $w=p\ell$ and $P=p^2$, each nonzero block requires
\begin{equation}\label{eq:cut-axes}
  m\ge w-P\nu_0(Q),\qquad
  D-m\ge w-P\nu_1(Q)\quad(\text{invariants only}).
\end{equation}
The first bound suffices in the full space. For invariants both are necessary and sufficient. For $m\ge t$ the forward
test at any $e\ge2$ prime to $p$ on the block is
\begin{equation}\label{eq:cut-power}
                  w-P\nu_{d_e}(Q)\le t+e(m-t).
\end{equation}
Multiples of $p$ impose no further constraint. In the invariant
case, for $D-m\ge t$, the reverse tests replace $m$ by $D-m$ and
$d_e$ by $1-d_e$. All these tests operate separately on the blocks.
\end{lemma}
\begin{proof}
The following calculation develops the one-chart formula of
\cite[Lemma~19.2, pp.~80--81]{PM}. First compute the $e$th power
of $U$ for any $e\ge1$. The integral first positive slot is
$((1+pu)^e-1)/p\equiv eu\bmod p$. By the binomial congruence in
Lemma~\ref{lem:ghost}, its $p$th power multiplied by $p$ agrees
with $p(eu)^p$ modulo $p^3$. The second ghost expands as
\[
 (1+pu^p+p^2v)^e
 \equiv 1+epu^p+p^2\left(ev+\binom e2u^{2p}\right)\pmod {p^3}.
\]
Subtracting $1+p(eu)^p$ and dividing by $p^2$ gives
\begin{equation}\label{eq:Ue}
 U^e=\left(1,eu,ev+\binom e2u^{2p}-c_eu^p\right),\qquad
           c_e=\frac{e^p-e}{p}\bmod p .
\end{equation}
The last quotient is integral by Fermat's congruence. For $e=P-1$
we have $e\equiv-1\bmod p^2$, $\binom e2\equiv1\bmod p$ and
$c_e=0$ because $p$ is odd. Lemma~\ref{lem:ghost} now gives
\[
                  U^{-1}=(1,-u,u^{2p}-v).
\]

Write $Q(T+a)=\sum_j q_{a,j}T^j$. Under the substitution
$v\mapsto v+a u^{2p}$ the block becomes
\[
       \sum_j q_{a,j}u^{\ell-2pj}v^j .
\]
Its terms have weights $p(\ell-2pj)+Pj=w-Pj$.
The largest surviving weight is $w-P\nu_a(Q)$.
The exponent pair recovers $\ell$ even after this substitution,
so distinct blocks cannot cancel. Taking $a=0$ proves the first
bound. Inversion replaces $Q(T)$ by $(-1)^\ell Q(1-T)$.
Its order at $0$ is $\nu_1(Q)$. This and \eqref{eq:reg} prove
the second bound and the converse.

If $p\nmid e$, Lemma~\ref{lem:move} permits $V=\mathbf1$.
Apply the preceding substitution with $a=d_e$, then replace
$(u,v)$ by $(eu,ev-c_eu^p)$. The resulting second coordinate is
$ev-c_eu^p+d_e e^{2p}u^{2p}$, as in \eqref{eq:Ue} since
$d_e e^{2p}=e(e-1)/2$ in $K$. The latter change preserves weight
exactly. Its inverse takes $(u',v')$ to
$(u'/e,(v'+c_e(u'/e)^p)/e)$, and both changes preserve the
homogeneous pieces since $u^p$ has weight $P$. This proves
\eqref{eq:cut-power}. If $p\mid e$, oddness of $p$ gives
$\binom e2=0$ in $K$. Then $U^e=(1,0,-c_eu^p)$. Substitution
cannot increase weight, even with the independent multiplier $V$,
because the polynomial $f(UV)$ already has degree at most $m$ in $U$
by Lemma~\ref{lem:ghost}. The cutoff is at least $m$.
Finally $\nu_{d_e}(Q(1-T))=\nu_{1-d_e}(Q)$ by the invertible
linear substitution $T\mapsto1-T$, proving the reverse assertion.
\end{proof}
\phantomsection\label{proof:short}
\begin{proof}[Proof of Theorem~\ref{main:short}]
For $e=1$, \eqref{eq:cut-power} is the first inequality of
\eqref{eq:cut-axes}. The right side of \eqref{eq:cut-power} is
nondecreasing in $e$ and $d_e$ depends only on $e\bmod p$.
Together with the assertion for multiples of $p$ this settles
$k=p-1$.

Suppose $1\le k\le p-2$ and a nonzero block meeting the first $k$
tests fails a later test. Then $w>t+(k+1)(m-t)$ by
\eqref{eq:cut-power}, so $\nu_{d_e}(Q)\ge1$ for $1\le e\le k$.
These $k$ points are distinct since $d_e=(1-e^{-1})/2$.
The point $1$ is distinct from them since it corresponds to
$e\equiv-1\bmod p$. In particular $n\ge k$, $w\ge2Pk$, and
\[
 \nu_0(Q)+\nu_1(Q)\le n-(k-1)\le w/(2P)-(k-1).
\]
In the invariant case, adding \eqref{eq:cut-axes} now gives
\[
 D\ge2w-P(\nu_0(Q)+\nu_1(Q))
     \ge3w/2+(k-1)P\ge(4k-1)P .
\]
This proves the invariant weight implication in each chart.

Use now only the first inequality in \eqref{eq:cut-axes}.
Since $\nu_0(Q)\le w/(2P)-(k-1)$, it gives
$m\ge w/2+(k-1)P$. Thus even without invariance,
\[
 D\ge m\ge w/2+(k-1)P\ge (2k-1)P=M_k .
\]
A failing index is at least $k+1$.
The strict inequality $w>(k+1)m-kt$ therefore implies
\begin{align*}
 kt &>(k+1)m-w\ge \frac{k-1}{2}w+(k+1)(k-1)P\\
    &\ge k(k-1)P+(k^2-1)P=(2k^2-k-1)P .
\end{align*}
The final estimate uses $k-1\ge0$ and $w\ge2kP$.
This proves the order implication without a weight hypothesis.

For sharpness in the invariant space, at $D=(4k-1)P$ take $m=(2k-1)P$, $\ell=2pk$, and
$Q(T)=\prod_{a=1}^k(T-d_a)$. Then $w=2Pk$,
$\nu_0(Q)=1$, $\nu_1(Q)=0$ and $D-m=w$.
Both regularity constraints hold with equality. Take
\[
 t=\left\lfloor\frac{(2k^2-k-1)P}{k}\right\rfloor+1
   =\left\lfloor m-\frac{P}{k}\right\rfloor+1\le m.
\]
Indeed $P/k\ge1$ since $k\le p-2$, and the floor plus one
is strictly greater than $m-P/k$. All first $k$ cutoffs are at least $m=w-P$, so their required
roots suffice. The root $d_{k+1}$ is absent and the next cutoff
is $m+k(m-t)<m+P=w$. Hence that test fails.
All reverse tests have cutoff at least $D-m=w$ and
therefore hold, as does the reverse order. We do not impose the
sum chart on this extremal example.

For the unrestricted space take $D=m=M_k$ with the same
$\ell,Q,t$, and make the form independent of $Y$. Explicitly it is
\[
      \sum_{j=1}^{k} q_j X_0^{m-w+Pj}
                   X_1^{\ell-2pj}X_2^j .
\]
Here $q_0=0$ and $m-w+Pj=P(j-1)\ge0$. Each term has
weight $m$ since
$m-w+Pj+p(\ell-2pj)+Pj=m$. The coefficient $q_k=1$ makes the
form nonzero. Its forward tests are exactly those of the preceding
block. This argument includes $k=1$, when $t=1$ and the first
missing test is the square. This proves Theorem~\ref{main:short}.
\end{proof}

\phantomsection\label{proof:opposite}
\begin{proof}[Proof of Theorem~\ref{main:opposite}]
For one vector alone of weight $m$, adding $e=1$ inserts its
polynomiality condition because $d_1=0$ and $t+(m-t)=m$.
Rearranging \eqref{eq:cut-power} gives the required multiplicity
$\lceil(w-t-e(m-t))/P\rceil$. Taking the largest nonnegative
requirement at $a$ gives exactly $R_a(m,\ell,J)$. The factors
$T-a$ for distinct $a$ are relatively prime, so one must and may
take a multiple of
\[
                       \prod_{a\in\F_p}(T-a)^{R_a(m,\ell,J)} .
\]
If the degree of this product exceeds $n$ only zero is allowed.
Otherwise the multiplier can be any polynomial of degree at most
$n-\sum_a R_a(m,\ell,J)$, giving the term in $h_m(J)$.
A nonzero block has
$m\ge w-P\nu_0(Q)\ge w-Pn\ge w/2$, so $\ell\le2m/p$.

Let $V_m$ denote all homogeneous forms in one vector of weight $m$
and $V_m(J)$ the admissible subspace just counted.
At bidegree $(m,D-m)$ we may use a product basis of
$V_m\otimes V_{D-m}$, as monomials in disjoint vectors give
independent products. The forward restrictions select
$V_m(J_X)\otimes V_{D-m}$, by extracting coefficients in $Y$.
The reverse restrictions similarly select
$V_m\otimes V_{D-m}(J_Y)$. Extend each admissible basis to a basis
of its full space. In this product basis the intersection
retains exactly the products from both admissible spaces. Its
dimension is $h_m(J_X)h_{D-m}(J_Y)$. Lemma~\ref{lem:move}
separates different $m$ in each direction, so summing over
$t\le m\le D-t$ proves the first formula.

For invariants the reverse conditions act on the same $Q$.
Lemma~\ref{lem:block} gives the maximum of the two required
multiplicities at each $a$. Applying the same factorization and
degree count yields the second summand. To bound its range add
the regularity conditions and use $\nu_0(Q)+\nu_1(Q)\le n$ to get
\[
          D\ge2w-Pn\ge3w/2,\qquad \ell\le2D/(3p).
\]
If $D<2t$, no eligible $m$ exists. Finally the case $k=p-1$
of Theorem~\ref{main:short} gives the unrestricted lists and
completes Theorem~\ref{main:opposite}.
\end{proof}

For both opposite charts alone, evaluation at ordinary targets
has a simple answer. If $D\ge2t$ then $X_0^t Y_0^{D-t}$
is invariant, nonzero at every ordinary target, and its two power
orders are $et$ and $e(D-t)$, both at least $(e-1)t$. For $D<2t$
the spaces vanish. The sum chart changes this conclusion as in
Proposition~\ref{main:finite}.

\section{Two corrections to a pairwise estimate}\label{sec:three}
For the kernels $A,B,C$ of Proposition~\ref{main:three} the number
$\eta$ measures a compatibility obstruction. A triple of
residues $(x+A,y+B,z+C)$ is pairwise compatible if $x-y\in A+B$,
$x-z\in A+C$ and $y-z\in B+C$. A common lift is a vector of $E$
belonging to all three cosets. We allow arbitrary residues in the
three quotients. Barritz's constant-residue setting
\cite[Section~1, p.~2]{Barritz} restricts the data before taking
its quotient, so neither the two-generator bound nor the growth
rate of the elementary divisors gives a bound here.

\phantomsection\label{proof:three}
\begin{proof}[Proof of Proposition~\ref{main:three}]
For a compatible triple, write $y-z=b+c$ with $b\in B$, $c\in C$. Then
$y-b=z+c$ belongs to $(y+B)\cap(z+C)$. Subtract its diagonal image to obtain
$(x'+A,0,0)$ with $x'=x-(y-b)=x-(z+c)$. The first
description puts $x'$ in $A+B$, the second in $A+C$.
Conversely each $x'$ in both sums yields a compatible triple
of this reduced form. The linear map sending $x'$ to its reduced
triple modulo the diagonal image is therefore onto. Its kernel
consists of those $x'$ for which $x'+A$ has a representative in
$B\cap C$, exactly the subspace $A+(B\cap C)$. Taking dimensions
gives the interpretation of $\eta$.

There is also an isomorphism
\[
 \frac{(A+B)\cap(A+C)}{A+(B\cap C)}
 \ \simeq\
 \frac{A\cap(B+C)}{(A\cap B)+(A\cap C)} .
\]
Write $x'=a+b=a'+c$ with $a,a'\in A$, $b\in B$, $c\in C$.
Send it to $c-b=a-a'$ modulo the denominator on the right.
Changing the decompositions changes the result by elements of
$A\cap B$ and $A\cap C$. Addition of decompositions proves
linearity. Given $c-b\in A$ with $b\in B,c\in C$, take
$x'=c=(c-b)+b=0+c$, proving surjectivity. If $c-b=h+j$ with $h\in A\cap B$
and $j\in A\cap C$, then $b+h=c-j\in B\cap C$ and
$x'=(a-h)+(b+h)$. Conversely a decomposition with $b=c$
maps to zero. This identifies the kernel.

For any two subspaces, the addition map from their external direct
sum onto their sum has kernel consisting of pairs $(h,-h)$ with $h$
in the intersection. The dimension of the sum thus equals the sum of
the two dimensions minus that of the intersection.
The numerator on the right has dimension $\dim A-\gamma$ by
the dimension formula for $A$ and $B+C$. The denominator has
dimension $\dim(A\cap B)+\dim(A\cap C)-\dim(A\cap B\cap C)$.
Subtracting gives the identity. Indeed, if $d_*=\dim(A\cap B\cap C)$ then
\[
 \eta=\dim A-\gamma-\dim(A\cap B)-\dim(A\cap C)+d_*
     =d_*-\beta-\gamma.
\]
Both signs follow from inclusions. This proves Proposition~\ref{main:three}.
\end{proof}

The identity applies separately on each filtered piece by taking
$E$ equal to that piece and intersecting every kernel with $E$
before forming the sums. For an independent lower bound on $\eta$
one can give vectors in $A\cap(B+C)$ and linear functionals on $E$
vanishing on $(A\cap B)+(A\cap C)$. An invertible square evaluation
matrix of size $h$ certifies $\eta\ge h$, since a relation modulo
the denominator would give a null vector of that matrix. Computing
the quotient from full matrices supplies no asymptotic lower bound.

\subsection{Symmetric tests in one chart}\label{sec:cycle}
Fix an integer $D>0$ and work in $\mathcal I_D$ at any length $s\ge2$.
The three directions are $X,Y,X+Y$ as above. In this subsection
$E$ denotes the subspace satisfying just the three directional
orders with a common threshold $t$. Fix a finite set of integers
$\mathcal H\subset\{2,3,\ldots\}$, with integer thresholds $b_h\ge0$
that do not vary with the chart. Define $P$ on $E$ to list the
coefficients of $F(G^h Z,Y)$ of $G_0$-exponent less than $b_h$
for all $h\in\mathcal H$. All remaining monomials are part of the index.
Taking the union of the supports for a basis of $E$ gives a finite
index set. Put $\tau F(X,Y)=F(Y,-X-Y)$, with Witt operations.

\begin{proposition}[Cyclic reduction]\label{prop:cyclic}
The subspace $K_{\rm all}$ passing every power test in every chart
is $\bigcap_{j=0}^2\ker(P\tau^j)$. If $p\ne3$, extend scalars to
a splitting field of $z^3-1$ and write $E_\omega=\ker(\tau-\omega I)$
in $E$. Then
\[
 \dim K_{\rm all}=\sum_{\omega^3=1}
      \left(\dim E_\omega-\operatorname{rank}(P|_{E_\omega})\right).
\]
In characteristic three, $K_{\rm all}\ne0$ if and only if
$\ker(P|_{E_1})\ne0$. More precisely, writing
$N=\tau-I$ in that characteristic,
\[
 \dim\ker(P|_{E_1})\le\dim K_{\rm all}
          \le 3\dim\ker(P|_{E_1}).
\]
\end{proposition}
\begin{proof}
Write $S=X+Y$. The change $(X,Y)\mapsto(Y,-S)$ takes the triple
$(X,Y,-S)$ to $(Y,-S,X)$, so $\tau^3=I$. Lemma~\ref{lem:ghost}
shows that the change preserves weight and invariance.
For the first-coordinate substitution $(U,V)$, the second and third
iterates in the tests read $F(V,-U-V)$ and $F(-U-V,U)$.
The first expression tests the sum $-U$ with complement $-U-V$.
The second tests the second vector $U$ with complement $-U-V$.
In either case $V\mapsto-U-V$ is an involution for fixed $U$.
It preserves the filtration by minimum $U$-weight since every new
monomial from $V$ has nonnegative $U$-weight, in both directions.
Witt negation on $U$ preserves each homogeneous weight. Thus $E$ is
stable. After $U=G^h Z$, the same changes are polynomial
automorphisms fixing $G_0$, with a possible negation of $Z$.
They preserve divisibility by every $G_0^{b_h}$. This proves
the intersection formula, including $\tau K_{\rm all}=K_{\rm all}$.

For $p\ne3$, the maps
$e_\omega=\frac13\sum_{j=0}^2\omega^{-j}\tau^j$
preserve $K_{\rm all}$. The identity
$\sum_{j=0}^2(\xi/\omega)^j=3\mathbf1_{\xi=\omega}$ on cube roots,
and $\tau e_\omega=\omega e_\omega$, show that they are orthogonal
idempotents summing to the identity. On $E_\omega$ the tests are
$P,\omega P,\omega^2P$. Rank-nullity on the direct sum gives the
formula. Extension of scalars preserves ranks by the minor criterion,
so also the dimension on the left.

For $p=3$ we have $N^3=0$ by the binomial theorem. On
$K_{\rm all}$ put $K_i=\ker(N^i|_{K_{\rm all}})$ for $0\le i\le3$.
Then $K_0=0$, $K_3=K_{\rm all}$ and $K_1=\ker(P|_{E_1})$.
For $1\le i\le3$ the map $N^{i-1}$ sends $K_i$ into $K_1$
with kernel $K_{i-1}$. Hence each quotient has dimension at most
$\dim K_1$, and summing the three dimensions proves both inequalities.
\end{proof}
A nonzero vector in the kernel on one eigenspace suffices for existence.
In a splitting field a nonzero kernel gives a nonzero solution over the
base field by equality of ranks. A test on a single eigenspace need
not prove nonexistence in the semisimple case. Nor does it certify
a prescribed nonzero value. Unequal profiles need not preserve $E$
or the intersection and are excluded here.

\section{Constructing the three matrices}\label{sec:matrix}
Here we give the matrix algorithm of
\cite[Sections~41.1--41.2, pp.~156--157]{PM} with the choices
needed for the finite systems. We then give a second construction
using roots. Let $D\ge2t$ and use the chart order $(X,Y),(Y,X),(S,Y)$.
Every coefficient below is taken in the prime field.

\subsection{A basis adapted to two orders}
Write a positive-slot monomial as $U^\alpha=\prod_{i=1}^{s-1}U_i^{\alpha_i}$
and its weight as $b(\alpha)=\sum_{i=1}^{s-1}p^i\alpha_i$.
For each $m$ with $t\le m\le D-t$, \eqref{eq:reg} requires both
weights of a polynomial and its inverse substitution to lie below
the respective cutoffs $m,D-m$. To find one basis for all $m$,
enumerate monomials of weight at most $D-t$ in increasing weight,
breaking ties by a fixed monomial order. A larger upper bound shared
by a finite family of systems also works. Pair each monomial with
its image by inversion $U\mapsto U^{N-1}$.

For each new pair reduce the second polynomial by previously stored
pairs. If its largest monomial, ordered by weight and then by the
tie rule, is an earlier leading monomial, subtract the earlier pair
multiplied by the ratio of the two coefficients. The largest monomial
strictly decreases at each cancellation and there are finitely many
monomials of bounded weight. The first polynomial retains its original
leading monomial, since all subtracted first polynomials precede it.
The second polynomial cannot become zero because inversion is an
involution. The result is a basis by triangularity, and its second
polynomials have distinct leading monomials. In either column of
pairs the largest leading monomial present in a nonzero combination
cannot cancel. Therefore selecting pairs $(f,f^\vee)$ with degrees
at most $m,D-m$ in the respective columns gives exactly a basis for
\eqref{eq:reg}. Retain one column $x^mf(U)$ for each such pair
and each eligible $m$. These columns already impose both axis orders.

\subsection{The sum order and the power equations}
At $Y=\mathbf1$ write $S=(z,S_1,\ldots,S_{s-1})$.
For each monomial of $f$, replace
$x^m U^\alpha$ by $X_0^{m-b(\alpha)}\prod_{i>0}X_i^{\alpha_i}$.
Substitute $X=S-\mathbf1$ using \eqref{eq:rec} with
$b_j=\mathfrak w_j(S)-1$. A resulting term
$z^a\prod_{i>0}S_i^{\lambda_i}$ has moving weight
$r=a+b(\lambda)$ and becomes $z^r U^\lambda$ in the normalized
sum chart. Collect all coefficients at $r<t$ as rows, one row per
$(r,\lambda)$. The nullspace gives the space $E$ of all three orders.

In the three respective expansions, the moving weights are $m,D-m,r$.
At each surviving weight $q$ apply \eqref{eq:move}. For each prescribed
$e$ substitute $U^e V$ by taking the ghost product
$\mathfrak w_j(U)^e\mathfrak w_j(V)$ in \eqref{eq:rec}.
For $p\nmid e$ use $V=\mathbf1$. In every other case keep the
positive slots of $V$ independent and of weight zero. For each
output monomial of $U$-weight greater than $t+e(q-t)$ collect a
row indexed by chart, $e,q$ and the full output monomial, including
any $V$-slots. The kernel of the resulting rows restricted to $E$
in each chart gives that chart's subspace. Indeed all forbidden
coefficients vanish precisely when the corresponding polynomial
has the required degree in $U$.

Two finite simplifications preserve the matrices.
First, compute integral ghosts modulo $p^s$ and divide only after
checking coefficientwise divisibility by $p^j$. The resulting
slot $j$ is known modulo $p^{s-j}$. This suffices in every later
ghost because its contribution is multiplied by $p^j$.
For $\mathfrak w_j(U)=1+R$ one has $p\mid R$, so binomial indices
$\ge s$ in $(1+R)^e$ vanish modulo $p^s$.
Second, define $b'(\alpha)=\sum_{i=1}^{s-1}i p^i\alpha_i$.
For every substitution used, the program checks on every monomial
of output slot $i$ that $b'$ of its $U$ part is at most $i p^i$.
Thus the ordinary output weight for input $U^\alpha$ is at most
$b'(\alpha)$, by $b\le b'$ and additivity in products.
If no such bound exceeds the cutoff, no new row can occur.
Otherwise terms whose output weight is at most their input weight
may still be discarded since $b(\alpha)\le q\le t+e(q-t)$.

\subsection{A second construction in length three}\label{sec:second}
For the three systems of Proposition~\ref{main:finite}, Theorem~\ref{main:short}
makes the square sufficient since $p=7$ and $D<7P=343$. We construct
all columns and square rows again using Theorem~\ref{main:opposite}
and Lemma~\ref{lem:block}. For each $m,\ell$ in the invariant sum
of Theorem~\ref{main:opposite} put
\[
 a_0=\left[\left\lceil(w-m)/P\right\rceil\right]_+,\qquad
 b_0=\left[\left\lceil(w-D+m)/P\right\rceil\right]_+.
\]
Use $Q(T)=T^j(1-T)^{b_0}$ for $a_0\le j\le n-b_0$.
Dividing by $T^{a_0}(1-T)^{b_0}$ gives a monomial basis, so
these are precisely enough columns for both axis orders.
With $Y=\mathbf1$ the column is
\[
 \sum_{h=j}^{j+b_0}(-1)^{h-j}\binom{b_0}{h-j}
 X_0^{m-w+Ph}X_1^{\ell-2ph}X_2^h .
\]
This follows by expanding $(1-T)^{b_0}$ in \eqref{eq:block}
and undoing normalization. Both exponents $m-w+Ph$ and
$\ell-2ph$ are nonnegative by the bounds on $h$.

For $S=(z,L,H)$ put $B_j(z)=z^j-1-(z-1)^j$. Subtracting
the unit in the three ghosts gives successively
\[
 X_0=z-1,\qquad X_1=L+B_p(z)/p,\qquad
 X_2=H+\frac{B_P(z)+p(L^p-X_1^p)}{P}.
\]
These are obtained by isolating $X_0$, then $pX_1$, then
$PX_2$ in the corresponding ghost equations. Both divisions
are performed over the integers before reducing. Expand each
column and impose the sum order as above. A slot monomial
with exponents $(a,i,j)$ contributes $T^j$ in its block with
$m=a+pi+Pj$, $\ell=i+2pj$. For a square test at moving
weight $q$, the required root multiplicity is
\[
             h_*=\left[\left\lceil(w-2q+t)/P\right\rceil\right]_+ .
\]
For the forward chart use the root $a_*=d_2=1/4$ at $q=m$.
For the reverse chart use $a_*=1-d_2$ at $q=D-m$ in the same
axis expansion. For the sum chart use $a_*=d_2$ at $q=m$ in
the expansion in the slots of $S$. For each $0\le h<h_*$ enter the
coefficient of $Z^h$ in $(a_*+Z)^j$, where $a_*$ is the
specified root. By the binomial theorem this equals
$\binom jh a_*^{j-h}$ for $h\le j$ and zero otherwise.
Summing over the same block computes exactly the coefficients
that must vanish for divisibility by $(T-a_*)^{h_*}$.
This construction uses neither the principal-power generator nor
triangularization of inversion.

\section{Exact elimination and evaluation}\label{sec:exact}
Given any matrix over $\F_p$, scan columns from left to right. In each
column with a nonzero entry below earlier pivot rows, swap a row
containing such an entry into the next pivot position. Normalize a nonzero leading entry by
multiplying its row by its inverse. Subtract its multiples from
lower rows to clear that column. Continuing in increasing column
order yields independent nonzero rows, since a first nonzero
coefficient in a relation would survive in its pivot column.
All changes preserve the solution space. Solving backward with
each free variable in turn equal to one and the others zero gives
a basis of the kernel, with an identity submatrix in the free
positions. Equivalently, a power row can be reduced in increasing
pivot order against the order rows. Its remaining coefficients in
the free positions describe the same functional on $E$, because
each subtraction uses an equation vanishing there.

Let $M_X,M_Y,M_S$ be the three power matrices on $E$.
Stacking equation rows gives intersections of kernels.
Stacking basis rows of subspaces gives their sum as row space.
Thus we can compute both presentations of $\eta$ separately by
the dimension rule $\dim(U_1\cap U_2)=\dim U_1+\dim U_2-\dim(U_1+U_2)$.
The two presentations give
\begin{align*}
 \eta&=\dim(A+B)+\dim(A+C)-\dim(A+B+C)-\dim(A+(B\cap C)),\\
 \eta&=\dim A+\dim(B+C)-\dim(A+B+C)-\dim((A\cap B)+(A\cap C)).
\end{align*}

\phantomsection\label{proof:finite}
\begin{proof}[Proof of Proposition~\ref{main:finite}]
Apply the two matrix constructions in Section~\ref{sec:matrix}.
Let $n_0$ be the number of columns, $r_0$ the sum-order rank,
$d=n_0-r_0$ and $r_1,r_2,r_3$ the ranks of one, two or three
stacked power matrices on $E$. We compute each individual rank and
each pair rank separately. They coincide within their respective
groups in each row. The exact outputs are
\[
\begin{array}{c|rrrrrr|rr}
 (D,t)&n_0&r_0&d&r_1&r_2&r_3&\gamma&\eta\\\hline
 (261,106)&1222&1117&105&61&83&83&18&4\\
 (274,111)&1392&1242&150&68&112&116&15&25\\
 (300,122)&1709&1550&159&75&133&137&17&37
\end{array}
\]
For clarity, $\dim A=d-r_1$ and $\dim(A\cap B)=\dim(A\cap C)=d-r_2$,
so $\beta=2(d-r_2)-(d-r_1)$. Substitution gives
\[
  2\cdot22-44=0,\quad 2\cdot38-82=-6,\quad
  2\cdot26-84=-32.
\]
Proposition~\ref{main:three} and direct elimination give the same dimensions.
\begin{align*}
 0+18+4&=22=105-83,\\
 -6+15+25&=34=150-116,\\
 -32+17+37&=22=159-137.
\end{align*}
The square covers every exponent by Theorem~\ref{main:short}.
We also test the full range $2\le e\le48$ directly.

To evaluate, let $K_0$ be the matrix with columns a basis of the
order kernel and $K_1$ a column basis of the kernel of the three
stacked power matrices on $E$. Then $K_0K_1$ gives coefficients
of a basis of $\mathcal T$ in the original $n_0$ columns, because $K_0$
identifies free coordinates with $E$. For each
$x\in\{1,2,3,4,5\}$ and $u,v\in\F_7$, evaluate each original
column at $(X_0,X_1,X_2)=(x,x^p u,x^P v)$, $Y=\mathbf1$.
Call the resulting $245$ by $n_0$ matrix $J_0$.
Thus $J_0K_0K_1$ is the table of all basis values. A zero row
means that every member vanishes there, while a nonzero entry
exhibits a detecting form.

In increasing weight order the three tables have ranks $20,30,21$.
In each table the seven rows at a fixed $(x,u)$ are identical.
Of the $35$ distinct inputs $(x,u)$ exactly $(2,0)$ and $(4,0)$
give zero rows. One column in each table is even nonzero at all
$33\cdot7=231$ remaining inputs. In the construction of
Section~\ref{sec:second}, ordering columns by increasing $(m,\ell,j)$,
pivots from left to right and free variables in increasing order,
zero-based indices of such columns are $0,31,2$ respectively.

Finally, every term in an initial column has $v$-degree at most
$\lfloor(D-t)/P\rfloor\le3$ by its moving weight bound.
At each of the $35$ fixed pairs $(x,u)$, subtracting the value at
$v=0$ gives a polynomial of degree at most three with seven roots.
It is identically zero, so the table is constant in $v$ even on
extension fields for these pairs. The matrix operations over
$\F_7$ remain valid over every extension, hence the same columns
span the extended solution space. The selected single column still
detects every remaining input with $x,u$ in the prime field. In particular the two indicated
lines are common zeros. This proves Proposition~\ref{main:finite}.
\end{proof}

\subsection{A wider finite comparison}
We compare powers $2,6$ with all powers in $92$ systems. In the
table $[a,b]_h$ denotes the integers $a,a+h,\ldots$ up to $b$,
and each offset is added separately to the listed threshold.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$(p,s)$& $D$& threshold & offsets\\\midrule
$(7,3)$ & $[94,174]_5$ & $\lfloor 2D/5\rfloor$ & $0,1$\\
$(7,3)$ & $[222,300]_{13}$ & $\lfloor 2D/5\rfloor$ & $0,2$\\
$(3,4)$ & $[86,119]_3$ & $\lfloor 5D/12\rfloor$ & $0,1$\\
$(2,5)$ & $[50,77]_3$ & $\lfloor 5D/12\rfloor$ & $0,1$\\\bottomrule
\end{tabular}
\end{center}
The order kernel is zero at $(p,s,D,t)=(3,4,89,38)$ and
$(2,5,53,23)$. On the remaining $90$ systems, the two-power
calculation gives $\eta>0$ in $38$ cases and $\gamma>0$ in $42$.
For all powers the respective counts are $38$ and $41$.
To obtain these numbers one uses $e=2$ at $p=7$ by
Theorem~\ref{main:short}, $2\le e\le26$ at $(p,s)=(3,4)$ and
$2\le e\le15$ at $(2,5)$ by Lemma~\ref{lem:move}, followed by
the elimination of Section~\ref{sec:exact}. In $15$ of the $20$
systems at $p=2$ the simultaneous nullity decreases. In particular
at $(D,t)=(59,25)$ and $(71,30)$ it drops from $2,7$ respectively
to zero. The two-power and full nullities agree on the $24$ rows
at $p=3$. This last observation is confined to the specified grid.

Besides the three cases in Proposition~\ref{main:finite}, the
following are exactly the systems with $\beta\le0$ and positive
nullity for all powers. Here $p=2$, $s=5$, and the ranks are
defined as in the preceding proof.
\[
\begin{array}{c|rrrrrrr}
(D,t)&d&r_1&r_2&\beta&\gamma&\eta&d-r_3\\\hline
(50,21)&56&50&55&-4&1&4&1\\
(53,22)&108&64&88&-4&8&5&9\\
(62,26)&132&93&123&-21&19&3&1\\
(65,27)&206&119&168&-11&14&17&20\\
(74,31)&261&184&236&-27&17&15&5
\end{array}
\]
The last row illustrates why both corrections matter. Even after
adding $\gamma$, the estimate $-27+17=-10$ is negative. The
remaining term gives $-10+15=5$, agreeing with $261-256=5$.

\section{The sharp fibre-degree threshold in length two}\label{sec:fiber}

We now allow different orders in the three charts, beginning in
length two. The number of powers tested and the degree in the
invariant fibre variable are distinct restrictions. For the latter
we use \emph{all} iterates through the fibre degree of the derivation in
\cite[Theorem~8.2 and Section~46]{PM}. The same determinant both
bounds the orders and removes common zeros on the ordinary locus.

\subsection{The local setting}
Use the ground field $K$ of characteristic $p$.
For this section only, write $x,y$ for the two base slots and $N$
for a positive fibre cap, and denote the fraction field of $K[x,y]$
by $\mathcal K$. For length-two Witt
vectors $X=(x,u)$ and $Y=(y,v)$ put
\[
 z=x+y,\qquad L=y^pu-x^pv,\qquad
 B_p=\frac{(x+y)^p-x^p-y^p}{p}.
\]
The last polynomial is computed over $\mathbb Z$ and then reduced into
$K$. We work in the invariant ring $R=K[x,y,L]$ of
\cite[Section~7]{PM}, with weights $1,1,2p$. The fibre degree is
$\deg_L$. The three charts have
\[
 (\ell_0,\ell_1,\ell_2)=(x,y,z),\qquad
 L_0=L_1=L,\qquad L_2=L-y^pB_p .
\]
For $t\in[0,1]$, writing $F=\sum_j c_{i,j}L_i^j$, define
\[
 \nu_{i,t}(F)=\min_j\{v_{\ell_i}(c_{i,j})+ptj\}.
\]
Here $v_{\ell}$ counts factors of the linear polynomial $\ell$ and
is infinite on zero. These orders are additive on products by
multiplication of lowest weighted parts in the chart polynomial ring.
For $t=1$ this is the directional order. For $t=1-1/e$, $1\le e<p$,
it equals the order after the power substitution in the tested
coordinate divided by $e$, by \cite[Lemma~7.3 and Section~46]{PM}.
Here are direct verifications of the coordinate assertions.
A principal unit $(1,\alpha)$ translates $(u,v)$ by
$(x^p\alpha,y^p\alpha)$. On $y\ne0$ choose $\alpha=-v/y^p$.
This identifies the localized invariant ring with $K[x,y,y^{-1},L]$.
On $x\ne0$ the analogous localization is $K[x,y,x^{-1},L]$.
Their intersection is $K[x,y,L]$ since $x,y$ are relatively prime
and $L$ is transcendental over $\mathcal K$.
In the sum chart the first positive slot of $X+Y$ equals
$u+v-B_p$, giving the displayed $L_2$. Swapping the two vectors
only changes the sign of $L$.
In any chart let $g=G_0$. The moving base of $G^e Z$ has order $e$
and its next slot is
$e g^{p(e-1)}G_1 Z_0^p+g^{pe}Z_1$.
The leading term of the moving determinant is therefore linear in
$G_1$ of order $p(e-1)$ with nonzero coefficient when $p\nmid e$.
The lowest possible terms from different fibre indices cannot cancel
because they have distinct degrees in $G_1$. For the directional
order the determinant has moving weight exactly $p$, again with
independent powers in the moving first positive slot. These facts
give the two asserted order formulas.
An ordinary point over an extension of $K$ is a pair with $xyz\ne0$.

\begin{lemma}[The determinant of the iterated derivatives]\label{lem:fibdet}
Let $F\ne0$ be homogeneous of weight $D$ and exact fibre degree
$n<p$. Write $r_+=\max(0,r)$. Then
\begin{equation}\label{eq:fibdet}
 \sum_{i=0}^2\sum_{j=0}^{n}
 \left\lceil\sup_{0\le t\le1}\{\nu_{i,t}(F)-pjt\}\right\rceil
 \le (n+1)(D-pn+n/2).
\end{equation}
At any prescribed ordinary point there is a homogeneous $\widetilde F$
over $K$, of weight $D+n$ and fibre degree at most $n$, nonzero
there, with $\nu_{i,t}(\widetilde F)\ge\nu_{i,t}(F)$ for all $i,t$.
\end{lemma}

\begin{proof}
Let
\[
 \partial=\partial_x-x^{p-1}y^p\partial_L,\qquad
 \mathcal D=xz\partial ,
\]
where $\partial_x$ holds $y,L$ fixed. Differentiating the integral
formula for $B_p$ before reduction gives
$\partial_x B_p=z^{p-1}-x^{p-1}$. Hence
$\partial L_2=-z^{p-1}y^p$ and $\partial L_0=\partial L_1=-x^{p-1}y^p$.
In charts $0,2$ the binary coefficient derivative costs at most one
unit of valuation, recovered by the factor $xz$. When differentiating
$L_i^j$ instead, the cost $pt$ is at most the order $p$ contributed
by $xz\partial L_i$. In chart $1$ the binary coefficient derivative
preserves $y$-divisibility and $\partial L_1$ contributes $p$.
Consequently $\mathcal D$ preserves every lower order bound, raises
the weight by one on nonzero outputs and does not raise fibre degree.

Work over $\mathcal K$. We claim that
$F,\mathcal DF,\ldots,\mathcal D^nF$ form a basis of $\mathcal K[L]_{\le n}$,
the polynomials of degree at most $n$ over $\mathcal K$. If a first dependence
occurs at index $r\le n$, the span of the first $r$ rows is stable
under $\mathcal D$ by Leibniz' rule and $\mathcal D(\mathcal K)\subset\mathcal K$.
Thus it is stable under $\partial=(xz)^{-1}\mathcal D$, hence also
under $\partial^p$. By the iterated product rule in characteristic
$p$, $\partial^p$ is a derivation. It kills $x,y$ and sends
$L$ to $-(p-1)!\,y^p$, so it equals
$-(p-1)!\,y^p\partial_L$ on $\mathcal K[L]$. Our span would contain
$\partial_L^jF$ for every $0\le j\le n$. These have distinct degrees
$n-j$ and nonzero leading coefficients since $n<p$. This contradicts
$r\le n$, proving the claim.

Let $A$ be the coefficient matrix of the basis just obtained in
$1,L,\ldots,L^n$. Its determinant is nonzero. The entry in row $r$,
column $j$ is binary homogeneous of degree $D+r-2pj$ when nonzero.
Each nonzero term of the determinant has degree
\[
 \sum_{r=0}^n(D+r)-2p\sum_{j=0}^n j=(n+1)(D-pn+n/2).
\]
Replacing $L$ by $L_i$ as the basis variable is unitriangular and
leaves the determinant unchanged. In this basis column $j$ is
divisible by the power of $\ell_i$ with exponent given by the
corresponding summand on the left of \eqref{eq:fibdet}, since
every row retains all the bounds. That summand is nonnegative by
$t=0$. The three linear factors are pairwise coprime. This proves
\eqref{eq:fibdet}.

For detection extend scalars to the field containing the point.
Let $V$ be the space of forms of weight $D+n$ and fibre degree at
most $n$ satisfying all the original lower bounds. It contains
$y^{n-r}\mathcal D^r F$ for $0\le r\le n$. The coefficient matrix
of these forms has nonzero determinant $y^{n(n+1)/2}\det A$.
Its adjugate expresses a nonzero binary polynomial in the
$K[x,y]$-module generated by $V$, with scalars now extended.
The following division argument uses \cite[Section~46.4]{PM} in
its binary elimination step. Write $\ell=x-\alpha y$, where
$\alpha$ is the ratio $x/y$ at the point. The form $\ell$ has zero
order in all three charts since $\alpha\ne0,-1$. Thus if
$\ell U\in V$, then $yU\in V$. Suppose all of $V$ vanishes at
the point. Among nonzero homogeneous binary polynomials in the module
choose $h$ of least $x$-degree. Then $\ell$ divides $h$ by homogeneity.
Keeping only homogeneous coefficients of the required degree $b$
in its representation, write
\[
 h=\sum_{j=0}^b \ell^j y^{b-j}v_j,\qquad v_j\in V.
\]
Since $\ell$ is prime and does not divide $y$, it divides $v_0$.
It follows that
\[
 yh/\ell=y^b(yv_0/\ell)+
          \sum_{j=1}^b\ell^{j-1}y^{b-j+1}v_j
\]
is binary, nonzero and still in the module, with smaller $x$-degree.
This contradiction proves detection. The inequalities defining $V$
are coefficient vanishing conditions over $K$, one finite collection
per chart and fibre index after taking the supremum as in
\eqref{eq:fibdet}. A basis over $K$ therefore spans after field
extension, and one basis member detects the given point.
\end{proof}

\begin{lemma}[Detection by counting dimensions]\label{lem:fibrank}
Fix an integer $0\le n<p$ and lower bounds on $\nu_{i,t}$ for
all $i,t$, independent of the weight. For $b\ge0$ let $V_b$
be the space in $R$ of weight $b$ and fibre degree at most $n$
satisfying these bounds. If
\[
 \dim_K V_W>n(n+1)/2,
\]
then for every ordinary point some member of $V_W$ is nonzero there.
\end{lemma}
\begin{proof}
Put $r_b=\dim_{\mathcal K}\operatorname{span}_{\mathcal K}(V_b)$ in $\mathcal K[L]_{\le n}$, and $V_{-1}=0$. We first show that
\[
 \dim_K V_b-\dim_K V_{b-1}=r_b.
\]
Extend $K$ by a transcendental element $a$ and evaluate $x=a,y=1$,
leaving $L$ free. In a coefficient matrix, a minor with fixed columns
is binary homogeneous since each column has a fixed binary degree.
Exactly the nonzero minors remain nonzero under evaluation. The
image dimension is therefore $r_b$. The kernel consists of forms
divisible by $x-ay$, by homogeneity in each column. This factor has
order zero in all charts, so the kernel equals $(x-ay)V_{b-1}$
over the extension. All the spaces commute with extension of scalars
by the coefficient description. Rank and nullity prove the identity.

Suppose some ordinary point is missed at weight $W$. The binary
division argument of Lemma~\ref{lem:fibdet} shows that the $\mathcal K$-span
at weight $W$ cannot contain $1$. Indeed one would clear binary
denominators and take a nonzero homogeneous component, obtaining
a binary polynomial in the module. Multiplication by $y$ gives
nested $\mathcal K$-spans, so no earlier span contains $1$ either. Thus
$r_W\le n$. Whenever $b<W$ and $r_b>0$, one has $r_{b+1}>r_b$.
Otherwise the two spans agree. As $\mathcal D V_b\subset V_{b+1}$,
their common span is stable under $\mathcal D$, hence under
$\partial_L$ by the $p$-th iterate calculation above. Repeated
differentiation of any nonzero member then gives a nonzero constant in $\mathcal K$, as every fibre degree is smaller than $p$. This would put
$1$ in the span. Consequently $r_b\le\max(0,n-W+b)$ for $0\le b\le W$.
Summing the dimension increments gives
$\dim_K V_W\le 1+2+\cdots+n$, a contradiction.
\end{proof}

\subsection{Arbitrary mixtures of powers with a fibre cap}

For each chart let $\lambda_i$ have a finite probability distribution
on $[0,1]$, allowing both endpoints. Define
\[
 h_i(t)=\Pr(\lambda_i\ge t),\qquad
 M=\sum_i\int_0^1h_i(t)^2\,dt,\qquad
 \mathcal S(F)=\sum_i\mathbb E\,\nu_{i,\lambda_i}(F).
\]
This extends the score defined for the slopes $1-1/e$ and $1$ in the introduction. For $1\le N<p$ let $P_N$ be the supremum of $\mathcal S(F)/D$ over nonzero
homogeneous $F\in R$ of positive weight $D$ and fibre degree at most
$N$. Write $P_N^{\rm pt}$ for the supremum of scores guaranteed at
every ordinary point, allowing the form to depend on the point but
requiring the same weight and the same lower bounds on all orders.

For $1\le n\le N$, let $m=(m_0,m_1,m_2)$ range over nonincreasing
integer step functions on the three intervals $[0,1]$ with values in
$\{0,\ldots,n\}$. Values at jumps may be chosen by either one-sided
limit. Set
\[
 \begin{aligned}
 U(m)&=\sum_i\int_0^1 h_i m_i,\qquad
 C(m)=\sum_i\int_0^1 m_i(m_i+1)/2,\\
 d_n(m)&=\max\{2n,n+C(m)/(n+1)\},\\
 \Gamma_N&=\max\left\{1,\max_{1\le n\le N}\sup_m U(m)/d_n(m)\right\}.
 \end{aligned}
\]

\begin{theorem}[Uniform finite-fibre formula]\label{thm:fibmix}
For all such distributions and $1\le N<p$,
\[
 \frac{\Gamma_N}{1+1/p}
 \ \le\ P_N^{\rm pt}\ \le\ P_N\ \le\
 \Gamma_N\left(1+\frac1{4p}\right).
\]
The supremum defining $\Gamma_N$ is attained by a finite sorting
procedure. For $T=\sqrt{M/2}$ one has
\[
 \max\{1,T-2/N\}\le\Gamma_N\le\max\{1,T\}.
\]
The upper estimate for $P_N$ still holds if one imposes the degree
cap separately on each geometric irreducible factor, with unrestricted
total degree.
\end{theorem}

\begin{proof}
For the upper bound first take $F$ of exact fibre degree $n\ge1$.
The minimum of affine functions defining $\nu_{i,t}$ has slopes
$p m_i(t)$ of the allowed kind outside finitely many breakpoints.
Write $b_i=\nu_{i,0}(F)$, $b=\sum_i b_i$. Integration and the
finite probability sum give $\mathcal S(F)=b+pU(m)$. For each $j$,
\[
 \sup_{0\le t\le1}\{\nu_{i,t}(F)-pjt\}
 =b_i+p\int_0^1(m_i(t)-j)_+\,dt,
\]
because the integrand before taking the positive part is
nonincreasing and thus positive on an initial segment only.
For an integer $0\le l\le n$, $\sum_{j=0}^n(l-j)_+=l(l+1)/2$.
Lemma~\ref{lem:fibdet} gives $D+n/2\ge b+p(n+C(m)/(n+1))$.
Also, $\ell_i^{b_i}$ divides $F$ as a polynomial in the three
variables, by the coefficient description. After dividing out their
product the fibre degree is still $n$, so $D\ge b+2pn$.
Consequently
\[
 D+n/2\ge b+p d_n(m),\qquad
 \mathcal S(F)\le\Gamma_N(D+n/2)\le\Gamma_N D(1+1/(4p)).
\]
For binary forms the sum of
the three orders is at most the degree. Both weight and score are
additive on products, and factors of a homogeneous form are
homogeneous by comparing smallest and largest weights. This proves
the factorwise assertion as well.

For the reverse bound fix $n,m$ and put
\[
 D=\left\lfloor p d_n(m)+\frac n2+\frac{3n}{n+1}\right\rfloor,\qquad
 A_{i,j}=\int_0^1(m_i(t)-j)_+\,dt.
\]
In each chart require $c_{i,j}$ to be divisible by
$\ell_i^{\lceil p A_{i,j}\rceil}$. This costs at most
$\lceil p A_{i,j}\rceil$ linear conditions, by expanding a homogeneous
binary coefficient in the coordinates $\ell_i$ and a complementary
linear form. Even if the exponent exceeds its degree this count
is an upper bound. Since $D\ge2pn$, the dimension before imposing
conditions is $(n+1)(D+1-pn)$. The total cost is at most
$p C(m)+3n$ since $A_{i,n}=0$. The dimension after imposing them
is at least
\[
 (n+1)(D+1-pn)-pC(m)-3n> n(n+1)/2
\]
by the choice of $D$. The coefficient bounds are equivalent to
$\nu_{i,t}\ge p\int_0^t m_i(v)\,dv$ for all $i,t$. Indeed,
\[
 A_{i,j}=\sup_{0\le t\le1}\left(\int_0^t m_i(v)\,dv-tj\right)
\]
by monotonicity. Lemma~\ref{lem:fibrank} now gives detection with
score at least $pU(m)$. The denominator satisfies
$D\le p d_n(m)+n/2+3n/(n+1)\le p d_n(m)(1+1/p)$ since $d_n(m)\ge2n$.
The binary form $x$ gives score one at every ordinary point.

For the sorting assertion fix $n$. The layer numbered $j$,
$1\le j\le n$, at $t$ in chart $i$ costs $j\,dt$ and contributes
$h_i(t)\,dt$ when included. Decompose each interval into the
finitely many constancy intervals of $h_i$. Sort the resulting
pieces of layers in nonincreasing order of $h_i/j$. For ties
use smaller $j$ first, then smaller $t$ within a chart, breaking
any remaining ambiguity by chart index. Take a prefix of the list,
possibly part of the final piece starting at its left endpoint.
For each chart all earlier layers at the same $t$ and all earlier
$t$ in the same layer have then been selected, up to endpoints.
The resulting multiplicities are admissible $m_i$. At a fixed
total cost this prefix maximizes $U$ even among unrestricted
selections. Indeed the omitted part of the prefix and the selected
part outside it for a competing choice have equal cost, and every
unit of the former contributes at least as much as every unit of
the latter. Along a single piece, $U$ is affine in cost. Splitting
also at $C=n(n+1)$ makes $d_n$ affine and positive on each segment.
The quotient has derivative of constant sign or zero. It suffices
to test endpoints, including the split point whenever present.

Finally put $V=\sum_i\int_0^1m_i^2$. Since $m_i\le n$,
$C(m)\ge(1+1/n)V/2$. Hence
\[
 d_n(m)\ge n+V/(2n)\ge\sqrt{2V},\qquad U(m)\le\sqrt{MV}.
\]
This gives the upper estimate, with $U=0$ if $V=0$.
For $T>1$ take $n=N$ and $m_i=\lfloor n h_i/T\rfloor$. Then
$U\ge2nT-3$, $C\le n^2+3n/2$ and $d_n\le2n+1/2$.
If $2nT\ge3$, the loss from $T$ is at most
$(3+T/2)/(2n+1/2)\le2/n$ because $T\le\sqrt{3/2}$.
For $2nT<3$ the lower estimate follows from $\Gamma_N\ge1$.
\end{proof}

\subsection{Closed formula for three prescribed slopes}

Suppose now that each $\lambda_i$ is deterministic. Let
$\Lambda=\lambda_0+\lambda_1+\lambda_2$.
When $\Lambda\le2$ Theorem~\ref{thm:fibmix} gives $\Gamma_N=1$.
For $2<\Lambda\le3$ put
\[
 J_n=\left\lceil\frac{\sqrt{1+8n(n+1)/\Lambda}-1}{2}\right\rceil,
 \qquad
 R_n=\frac{\Lambda J_n}{n+\Lambda J_n(J_n+1)/(2(n+1))}.
\]

\begin{corollary}[First strict improvement]\label{cor:fibfirst}
For $2<\Lambda\le3$ one has
\[
 \Gamma_N=R_N,\qquad
 R_N>\frac{2\Lambda}{2+\Lambda}
 \quad\Longleftrightarrow\quad
 N>\frac{\Lambda+2}{\Lambda-2}.
\]
For $T=\sqrt{\Lambda/2}$ one has, uniformly in $2<\Lambda\le3$,
\[
 R_N=T-\frac{T(T-1)}{2N}+O(N^{-2}).
\]
In particular for $N\to\infty$ with $N=o(p)$ the two suprema of
Theorem~\ref{thm:fibmix} have the same expansion through order $1/N$.
\end{corollary}

\begin{proof}
The active intervals have total length $\Lambda$ and their rewards
are one per layer. After the first $j$ whole active layers the
reward and cost are $\Lambda j$ and $\Lambda j(j+1)/2$. Inactive
pieces cannot improve the quotient. First ignore the lower bound
$2n$ in $d_n$ and use $n+C/(n+1)$ instead. The maximum is attained
after a whole layer by the same affine-quotient argument as above.
The reciprocal at $1\le j\le n$ is
\[
 b(n,j)=\frac{n}{\Lambda j}+\frac{j+1}{2(n+1)},\qquad
 b(n,j+1)-b(n,j)=\frac1{2(n+1)}-\frac{n}{\Lambda j(j+1)} .
\]
The first $j$ with $\Lambda j(j+1)\ge2n(n+1)$ is $J_n\le n$.
It minimizes $b$, including the tie case. Its cost is at least
$n(n+1)$, so restoring the lower bound on $d_n$ leaves the same
optimum $R_n$.

To compare consecutive degrees take $j=J_n$. If
$\Lambda j(j+1)\ge2(n+1)(n+2)$, then
\[
 b(n+1,j)-b(n,j)=
 \frac1{\Lambda j}-\frac{j+1}{2(n+1)(n+2)}\le0 .
\]
Otherwise
\[
 b(n+1,j+1)-b(n,j)
 =(n-j)\left(\frac1{2(n+1)(n+2)}-\frac1{\Lambda j(j+1)}\right)\le0 .
\]
Taking the minimum at $n+1$ proves $R_{n+1}\ge R_n$ and yields
$\Gamma_N=R_N$ since $R_1=2\Lambda/(2+\Lambda)>1$.
For $n\ge2$ the final layer $j=n$ is a minimizer exactly when
$b(n,n)\le b(n,n-1)$, equivalently
$\Lambda(n-1)\le2(n+1)$. It gives the same score as $R_1$.
If the inequality is reversed strictly, the penultimate layer
gives a strict improvement. The case $n=1$ and the rearrangement
$n(\Lambda-2)\le\Lambda+2$ prove the stated threshold.

For the expansion set $u=\sqrt{n(n+1)}/T$. Then
$(J_n-1)J_n<u^2\le J_n(J_n+1)$, whence $|J_n-u|<1$.
Completion of the square gives
\[
 R_n^{-1}=
 \frac{\sqrt{n/(n+1)}}{T}
 +\frac1{2(n+1)}
 +\frac{(J_n-u)^2}{2J_n(n+1)} .
\]
Since $T\le\sqrt{3/2}$, the last term is uniformly $O(n^{-2})$.
Expanding the square root at $1/n=0$ gives
$R_n^{-1}=T^{-1}+(1-T^{-1})/(2n)+O(n^{-2})$. Taking the reciprocal
gives the formula. The multiplicative errors in
Theorem~\ref{thm:fibmix} contribute $O(1/p)=o(1/N)$ in the stated
growing range.
\end{proof}

\begin{corollary}[Signature $(3,3,4)$]\label{cor:fib334}
For $(\lambda_0,\lambda_1,\lambda_2)=(2/3,2/3,3/4)$ the least
fixed fibre cap giving a positive asymptotic gap above $50/49$ is
$50$, with or without prescribed evaluation. The limiting optimum
there is $2499/2449$. For each prime $p>50$ set
\[
 D_0=\lfloor (61225p+625)/612\rfloor .
\]
There is a nonzero form of weight $D_0$ and fibre degree at most
$50$ with the three simultaneous bounds $\nu_{i,\lambda_i}\ge49p\lambda_i$.
At weight $D_0+25$ and the same fibre cap, these bounds are attainable
at any prescribed ordinary point with nonzero evaluation.
The latter score exceeds $50/49$ for $p>31850$.
\end{corollary}
\begin{proof}
Here $\Lambda=25/12$, $(\Lambda+2)/(\Lambda-2)=49$,
$J_{50}=49$ and
\[
 R_{50}=\frac{1225/12}{50+(25/12)\,49\cdot50/(2\cdot51)}
        =\frac{2499}{2449}=\frac{50}{49}+\frac1{120001}.
\]
The limit and minimality follow from Theorem~\ref{thm:fibmix} and
Corollary~\ref{cor:fibfirst}. In particular the tie at $49$
gives no asymptotic gain.

For the finite estimate impose divisibility in fibre index $j$
by $\ell_i^{\lceil(49-j)_+p\lambda_i\rceil}$ for $0\le j\le50$. Since $61225/612=100+25/612$,
there are $51(D_0-50p+1)$ coefficients. Before rounding, the
cost is $(25/12)\,1225p$. In chart $0$ or $1$, successive
groups of three positive indices $l=49-j$ contribute a total
ceiling excess of one since $p$ is prime to three. The final
index contributes at most $2/3$. In chart $2$ the groups of
four contribute $3/2$ each and the final index at most $3/4$.
Thus the excess is at most
$2(16+2/3)+12\cdot3/2+3/4=625/12$.
Since $51(61225/612-50)=(25/12)1225$, the choice of $D_0$
leaves strictly positive dimension. Increasing the weight by $25$
adds $25\cdot51=50\cdot51/2$ to the dimension lower bound.
The same cuts express the three stated lower bounds, so
Lemma~\ref{lem:fibrank} gives detection.
The guaranteed score after detection is at least
\[
 \frac{1225p/12}{D_0+25}\ge
 \frac{1225p/12}{61225p/612+25+625/612}.
\]
This exceeds $50/49$ when
$p(2401/24-61225/612)=p/1224>25+625/612$, as asserted.
Moreover if $p>249851/4$, then $p/1224>25+625/612+2401/96$.
The same lower bound then exceeds
$(50/49)/(1-1/(4p))>(50/49)(1+1/(4p))$. By the factorwise upper bound in
Theorem~\ref{thm:fibmix}, such detectors must contain a
geometric factor of fibre degree exactly $50$.
\end{proof}

These are local statements. The minimality assertion concerns a
strict gain bounded away from zero as $p$ grows. It allows gains
of order $1/p$ below the threshold and does not on its own bound
the height of an integer sum.

\begin{proof}[Proof of Theorem~\ref{main:fibre}]
For the deterministic slopes of the statement,
Theorem~\ref{thm:fibmix} squeezes both suprema to $\Gamma_N$
as $p$ tends to infinity at fixed $N$. Corollary~\ref{cor:fibfirst}
identifies the first strict improvement and Corollary~\ref{cor:fib334}
evaluates it at the stated signature. This proves Theorem~\ref{main:fibre}.
\end{proof}

\section{Length three with different multiplicity laws in the three charts}
\label{sec:mixed}
Work over a
field of odd prime characteristic $p$. In this section $D$ is the
ordinary weight and $P=p^2$, $N_D=D/P$. Use $C_i$ to denote the substitution from chart variables to
the original pair, so that $C_0(U,V)=(U,V)$, $C_1(U,V)=(V,U)$
and $C_2(U,V)=(U-V,V)$. In each chart take a finite nonempty set $E_i$
of positive integers less than $p$ and probabilities $\alpha_{ie}$
on it. For a nonzero homogeneous form $F$ of positive weight $D$ on two Witt vectors of
length three set
\[
 \mu_{i,1-1/e}=e^{-1}\operatorname{ord}_{G_0}F(C_i(G^e Z,Y)),\qquad
 \mathcal S(F)/D=D^{-1}\sum_{i=0}^2\sum_{e\in E_i}\alpha_{ie}\mu_{i,1-1/e}.
\]
The letters $G,Z,Y$ denote independent Witt vectors. There is no factor $1/P$ in this order. The law is formal and need not arise
from a triple of integers.

\begin{theorem}[A finite-dimensional convex test]\label{thm:convex}
Take the triangle $\mathcal T=\{(x,v):0<v<x<1\}$ with probability
measure $2\,dx\,dv$. For real vectors $d_i=(d_{ie})_{e\in E_i}$
define
\[
 Z_i(x,v)=\max_{\varnothing\ne A\subseteq E_i}
 \frac{2x|A|-v-\sum_{e\in A} e d_{ie}}{\sum_{e\in A}e},
 \qquad
 \Psi_i(d_i)=\sum_e\alpha_{ie}d_{ie}+\mathbb E_{\mathcal T} Z_i .
\]
If $\sum_i\inf_{d_i}\Psi_i(d_i)<1$, then uniformly for $p>\max_i\max E_i$,
$p$ odd, and all sufficiently large $D/p^2$ there is a nonzero
form with $\mathcal S(F)>D$. Each $\Psi_i$ is convex and invariant
under adding the same constant to each entry of $d_i$.
\end{theorem}
\begin{proof}
The maximum of finitely many affine functions is convex. Adding a
constant translates $Z_i$ by its negative and the linear average by
the same positive increment. Choose vectors with $\sum_i\Psi_i<1$.
Take real numbers $\gamma_i$ with
\[
 \sum_{i,e}\alpha_{ie}d_{ie}<\sum_i\gamma_i<
 1-\sum_i\mathbb E_{\mathcal T} Z_i .
\]
Fix a sufficiently small $\epsilon>0$. Put $b_i=1/3+\epsilon\gamma_i$
and impose $\mu_{i,1-1/e}\ge D q_{ie}$ with $q_{ie}=b_i-\epsilon d_{ie}$.
All quotas are in $(0,1/2)$ for small $\epsilon$, and their
weighted sum is strictly larger than one by the first inequality.

We describe the common subspace using Lemma~\ref{lem:block}.
Write $X/Y=[x](1,u,v)$ after inverting both bases, as in
\eqref{eq:bis}. Give $u,v$ the auxiliary degrees $p,2P$.
Keep only blocks of auxiliary degree $w\le2\epsilon D$.
This bound is intrinsic to the space in all three charts.
Under interchange of $X,Y$ the principal unit becomes
$(1,-u,u^{2p}-v)$ by the multiplication formula in odd characteristic,
so the bound is unchanged. To pass to the sum chart use
$(X+Y)/Y=[x](1,u,v)+[1]$ and divide by $[x+1]$.
Addition at index $j$ uses only indices at most $j$ and has
ordinary weight $p^j$ in slots of weights $p^i$. Its auxiliary
degree is at most $jp^j$, since each such slot has auxiliary
degree $ip^i\le jp^i$. Division by the base lift only scales
slots by rational functions of $x$, of auxiliary degree zero.
The inverse change, subtracting $[1]$, has the same bound.
These checks on the localization determine the polynomial identities
by injectivity. After collecting powers of the new base ratio, every
coefficient therefore satisfies the cutoff. Thus all three charts
give bases of the same subspace.

For a block of moving weight $m$ and index $\ell$ write
$\ell=h+2pr$ with integers $0\le h<2p$ and $r\ge0$. Then
$w=ph+2Pr$ and the block polynomial $Q(T)$ has degree at most $r$.
For a real number $a$ let $a_+=\max(a,0)$. By \eqref{eq:cut-axes}, $Q$ must have
orders at least $\lceil(w-m)/P\rceil_+$ at zero and
$\lceil(w-D+m)/P\rceil_+$ at one. Dividing by these two coprime
powers leaves dimension
\[
 L_{m,h,r}=
 \big(r+1-\lceil(w-m)/P\rceil_+-\lceil(w-D+m)/P\rceil_+\big)_+ .
\]
For each $e\in E_i$ a sufficient extra condition is divisibility
by $(T-d_e)^{j_e}$, where $d_e=(e-1)/(2e)$ in $K$ and
\[
 j_e=\left\lceil(e q_{ie}D-em+w)/P\right\rceil_+ .
\]
Indeed the power order of a nonzero block is
$em-w+P\nu_{d_e}(Q)$ by the computation of
Lemma~\ref{lem:block}, including the independent multiplier.
For $e=1$ this follows from the bound on the degree before any
power substitution, using $d_1=0$. Thus even with repeated tests
the codimension in the block is at most $\min(L_{m,h,r},\sum_e j_e)$.

Divide dimensions by $2pDN_D^2$. Use $u$ now as a real integration variable. With $u=r/N_D$ and $\xi=m/D$ the
limiting dimension $V$ and chart costs $C_i^*$ are
\[
 \begin{aligned}
 L(\xi,u)&=\big(u-(2u-\xi)_+-(2u-1+\xi)_+\big)_+,\\
 J_i(\xi,u)&=\sum_{e\in E_i}(2u+e(q_{ie}-\xi))_+,\\
 V&=\int_0^\epsilon\!\int_0^1 L\,d\xi\,du,\qquad
 C_i^*=\int_0^\epsilon\!\int_0^1\min(L,J_i)\,d\xi\,du .
 \end{aligned}
\]
Indeed $ph/P<2$, so rounding and the shift of $w$ change the
normalized block dimension by at most $7/N_D$, and the sum of
multiplicities by at most $3|E_i|/N_D$. The last allowed $r$ is
$\lfloor\epsilon N_D-h/(2p)\rfloor$. The mesh is $(1/D,1/N_D)$ and
the boundary strips have area $O(1/N_D)$. Each integrand is bounded
and Lipschitz with constants depending only on the chosen exponents.
After averaging over $2p$ values of $h$ the total error is
$O_{E_0,E_1,E_2}(1/N_D)$, uniformly in $p$.

For $\epsilon<1/4$ and $0<y<u$, the condition $L>y$ is exactly
$u+y<\xi<1-u-y$, giving $V=\epsilon^2/2-\epsilon^3$.
On writing $u=\epsilon x$, $y=\epsilon v$, the condition $J_i>y$
means some nonempty subsum before taking positive parts exceeds $y$,
equivalently $\xi<b_i+\epsilon Z_i(x,v)$. As $\epsilon$ tends to
zero this endpoint converges uniformly to $1/3$. It therefore
lies strictly between the two endpoints for sufficiently small
$\epsilon$. Integrating the length of the intersection gives
\[
 C_i^*=\frac{\epsilon^2}{2}
  \big[b_i+\epsilon(\mathbb E_{\mathcal T} Z_i-1)\big],
\]
since $\mathbb E_{\mathcal T}(x+v)=2\int_0^1(x^2+x^2/2)\,dx=1$. Thus
\[
 V-\sum_i C_i^*=
 \frac{\epsilon^3}{2}\big(1-\sum_i\gamma_i-\sum_i\mathbb E_{\mathcal T} Z_i\big)>0 .
\]
The codimension of an intersection is at most the sum of the
codimensions. Taking $N_D$ large absorbs the errors and proves existence.
\end{proof}

\subsection{Explicit separation for two exponents}
Fix $n\ge6$. In chart $i$ use mass $t_i$ at $n$ and $1-t_i$ at $2$.
Let $h=1-2/n$. For $0<z\le1$ define
\[
 \tau_n(z)=\frac n{n+2}-
 \frac{n(n-5)-2(n-2)^2\big(z^3/(n-1)+(1-z)^3\big)}
 {3(n-2)(n+2)z}.
\]
\begin{corollary}\label{cor:mixtures}
If $\sum_i z_i(t_i-\tau_n(z_i))>0$ for some $0<z_i\le1$, the
length-three score can exceed one. For a common $t_i=t$, the
least sufficient threshold of this one-parameter test is
$\tau_n(z_n)$, where $z_n$ is the unique root in $(1/2,1)$ of
\[
 n(n-5)(n-1)+2(n-2)^2
 \big[2z^3+(n-1)(-1+3z^2-2z^3)\big]=0.
\]
The minimizing threshold is strictly smaller than the value at
$16/25$ for $n=6$ and at $1/2$ for $n\ge7$. In particular $\tau_7(z_7)=2/3$.
\end{corollary}
\begin{proof}
In one chart set $d_2=hz$, $d_n=0$. The three functions in the
maximum for $Z_i$ are
\[
 A=x-v/2-hz,\qquad B=(2x-v)/n,\qquad C=(4x-v-2hz)/(n+2).
\]
The differences $A-C$ and $B-C$ are
\[
 \frac n{2(n+2)}(2h(x-z)-v),\qquad
 \frac2{n(n+2)}((n-2)(z-x)-v).
\]
Their positive regions are disjoint. The expectation of $C$ is
$(7/3-2hz)/(n+2)$. For $A-C$ extend $v$ to $[0,\infty)$ and
integrate over $z<x<1$, giving at most
$2(n-2)^2(1-z)^3/(3n(n+2))$. For $B-C$ set $x=w+v$.
The integral over $w,v\ge0$ of $(a-bw-cv)_+$ is $a^3/(6bc)$
by integrating in $v$ first. Here $(a,b,c)=((n-2)z,n-2,n-1)$
and the support has $w+v\le z$. Including the factor from the
density gives $2(n-2)^2z^3/(3n(n+2)(n-1))$.
Adding the linear term $(1-t_i)hz$ gives
$\Psi_i-1/3\le hz(\tau_n(z)-t_i)$. Theorem~\ref{thm:convex}
now applies.

Multiplying $\tau'_n(z)$ by $3(n-2)(n+2)(n-1)z^2$ gives the
displayed polynomial. Its derivative is
$12(n-2)^2z[(n-1)-(n-2)z]>0$ on $(0,1)$. Its values at $1/2$ and $1$
are $-(n^2+10n-12)/2$ and $n(n-5)(n-1)+4(n-2)^2$.
For $n=6$ its value at $16/25$ is $-7826/15625$.
Thus the minimizing point strictly improves $16/25$ for $6$
and $1/2$ for $n\ge7$. For $n=7$ substitution gives $z_7=3/5$
and the asserted value.
\end{proof}

\begin{example}[Unequal laws]\label{ex:unequal}
Take $n=6$, $(t_0,t_1,t_2)=(14,142,199)/200$ and
$(z_0,z_1,z_2)=(34,130,200)/200$.
The sum in Corollary~\ref{cor:mixtures} is $2663/3750000>0$.
For each chart the tail function
equals $1$ up to $1/2$, then $t_i$ up to $5/6$, and zero thereafter.
At length two the integral of the squared tails in \cite[Theorem~46.1]{PM} is
\[
 M=\frac32+\frac13\sum_i t_i^2=\frac{79987}{40000}.
\]
Hence $(1/2+1/(4p))M\le1$ for $p\ge3077$ since $M/(4-2M)=79987/26$.
The cited upper bound rules out any gain there at length two.
Conversely $X_0^D$ contributes $D$ in the first chart and
zero in the other two charts since the base of $U-V$ has a term
independent of the moving vector. Thus $\mathcal P_2=1$.
For those primes length three succeeds for $D/p^2$ sufficiently
large. This example compares formal laws. It makes no assertion
of arithmetic realization.
\end{example}

\begin{proof}[Proof of Corollary~\ref{main:mixed}]
The witnesses in Example~\ref{ex:unequal} meet the strict inequality
of Corollary~\ref{cor:mixtures}. The length-two bound in that
example and the length-three construction in Theorem~\ref{thm:convex}
therefore give Corollary~\ref{main:mixed}.
\end{proof}

\begin{corollary}[The common law on two and seven]\label{cor:common-seven}
Suppose $p>7$ and use the same mass $t\in[0,1]$ at $7$ in each
chart, with all other mass at $2$. For $t>2/3$ an invariant
of score greater than one exists in length three at every
sufficiently large $D/p^2$. For $t^2<7/15$, put
$M=3/2+15t^2/14$. At length two the supremum equals one for
$p\ge M/(4-2M)$.
\end{corollary}
\begin{proof}
Over an algebraically closed field the squared-tail estimate
of \cite[Theorem~46.1, p.~168]{PM} bounds $\mathcal P_2$ above
by $\max(1,\sqrt{(1/2+1/(4p))M})$, where $M$ is the sum of the
three integrals on $[0,1]$ of the squared tail probabilities.
The bound also holds before extension since extension can only
increase the supremum. Here each tail is $1$ up to $1/2$, then
$t$ up to $6/7$, then zero, apart from endpoint conventions.
Thus $M=3(1/2+(6/7-1/2)t^2)$, which is less than $2$ precisely
for $t^2<7/15$. Multiplication by $4p>0$ shows that
$(1/2+1/(4p))M\le1$ is equivalent to $p(4-2M)\ge M$.
The monomial $X_0^D$ gives the reverse bound as in
Example~\ref{ex:unequal}.

For length three take $z_i=3/5$ in Corollary~\ref{cor:mixtures}.
Since $(3/5)^3/6+(2/5)^3=1/10$,
$\tau_7(3/5)=7/9-(14-5)/81=2/3$. The strict test is
$9(t-2/3)/5>0$. The existence and weight assertion follow from
Theorem~\ref{thm:convex}. Finally $7/15-4/9=1/45>0$,
so the stated interval is nonempty. The sufficient tests do not
classify both endpoints.
\end{proof}

\section{Eliminating the last Witt coordinate by a differential resultant}
\label{sec:differential-descent}

We extend the differential resultant of \cite[Section~46]{PM}
to the last slot at every length. We use the fibre degree bound of
\cite[Corollary~40.4, proof, p.~155]{PM} and the mixed laws of
Section~\ref{sec:mixed}. All statements concern local orders.
The three laws are fixed as the length varies. Throughout this
section $P=p^{s-1}$ varies with $s$. The subscript of the supremum
will always denote length, with no cap on fibre degree.

Work over an algebraically closed field $K$ of characteristic $p>0$.
For a pair $X,Y$ of $p$-typical Witt vectors of length $s$, slot $j$
has weight $p^j$ starting at $j=0$. For each of the three charts
$(A,B)=(X,Y),(Y,X),(X+Y,Y)$, indexed respectively by $i=0,1,2$,
write $F_i(A,B)$ for the same polynomial in that chart.
A probe $\lambda$ is either $1-1/e$ for a positive integer $e$
prime to $p$, or $1$. In the first case put
$\mu_{i,\lambda}(F)=e^{-1}\operatorname{ord}_{G_0} F_i(G^e Z,B)$
for independent Witt vectors $G,Z,B$. In the second case use the
minimum weight in $A$ of the monomials of $F_i$. With finite
probability laws on these probes put
\[
 L_*=\sum_i\mathbb E\lambda_i,\qquad
 \mathcal S(F)=\sum_i\mathbb E\mu_{i,\lambda_i}(F),\qquad
 \mathcal P_s=\sup_{F\ne0} \mathcal S(F)/D,
\]
where $F$ is homogeneous of weight $D>0$ and length $s$. The score
of a nonzero constant is zero.

\begin{theorem}\label{thm:differential-descent}
Assume $L_*\ge2$. Then $\mathcal P_1=1$, and for $s\ge2$ and $P=p^{s-1}$,
\begin{equation}\label{eq:differential-descent}
 \mathcal P_s\le
 \left(1-\frac1s+\frac{1}{2sP}\right)\mathcal P_{s-1}+\frac{L_*}{2s}.
\end{equation}
In particular, if $\mathcal P_2=1$ and $L_*=2+\eta$, then
\[
 \mathcal P_3\le 1+\frac{\eta}{6}+\frac{1}{6p^2},\qquad
 \mathcal P_s\le1+\frac{\eta}{2}\left(1-\frac2s\right)
       +\frac{L_*}{4s}\sum_{j=3}^s p^{1-j}\qquad(s\ge3).
\]
\end{theorem}

\begin{proof}
\emph{Reduction to irreducible invariants.}
The leading coefficient construction of \cite[Section~40.1]{PM} allows us
to assume invariance under simultaneous multiplication by principal
Witt units (those of base coordinate $1$). Indeed, in an additional
generic unit the last slot translates by a polynomial in the lower
slots under multiplication by a fixed principal unit. Successive
leading coefficients starting with the last parameter are invariant.
All required divisibilities persist because the unit can be absorbed
in $Z,B$, and its multiplication preserves weight in $A$.
Each irreducible factor is homogeneous by the positive grading.
Moreover, each is invariant. Substitution of a generic principal
unit is a polynomial automorphism over the parameter ring, with
inverse given by multiplication by its inverse. It permutes the
irreducible factors up to constants by unique factorization in
the polynomial ring including the parameters. At the identity
each transformed factor is the original one. The orders are additive
on products, so it suffices to treat one irreducible invariant $F$.

Write $x=X_0$, $y=Y_0$, $Q=X/Y$, $r=Q_0$, $v=Q_{s-1}$,
and $Q_{<}=(Q_0,\ldots,Q_{s-2})$. On $y\ne0$ we have
\[
 F(X,Y)=y^D f(Q),\qquad f(Q)=F(Q,1).
\]
Use invariance and scaling by
the Teichm\"uller vector $[y]=(y,0,\ldots,0)$. The transformation
$(X,Y)\leftrightarrow(Q,Y)$ is invertible after inverting $y$.
Thus, if $m=\deg_v f>0$, then $f$ is irreducible over
$K(Q_{<})$ as a polynomial in $v$, by localization and Gauss's lemma.
If $m=0$, the polynomial already comes from length $s-1$.
For $m>0$ we use the following precise public input
\cite[Lemma~40.2, Theorem~40.1, proof, and Corollary~40.4,
pp.~153--155]{PM}. In a principal-unit invariant of weight $D$
the degree of $F(Q,\mathbf1)$ in the last quotient slot is at most
$D/(sp^{s-1})$. To recall how the normalization enters, the
projective bundle construction there applies to the power
$F^{sP}$ and gives degree at most $(sP)(D/s)/P=D$ on the last
projective line. On its affine chart the polynomial is $f^{sP}$,
of degree $sPm$. Hence $Pm\le D/s$. The base field here is
algebraically closed, the form is invariant of positive weight and
the normalized representative is exactly \eqref{eq:norm}, as required.

In each chart let $f_i(Q)=F_i(Q,1)$. The tame order is given by
$e^{-1}\operatorname{ord}_{G_0} f_i(G^e)$. Indeed the unit $Z/B$
has an $e$-th root after an algebraic extension of the coefficient
field, obtained by solving successively for the slots. Multiplying
$G$ by this root is invertible and preserves its base ideal.
The directional order is the least weighted degree of $f_i$,
as multiplication by the fixed generic unit $B^{-1}$ is invertible
and homogeneous in $A$.

\emph{The invariant vector field.}
Set
\[
 \omega_a(Q)=\sum_{j=0}^a Q_j^{p^{a-j}-1}\,dQ_j,\qquad
 \omega_a(\delta)=\begin{cases}1&a=0,\\0&a>0.\end{cases}
\]
The triangular system defines a polynomial derivation with
$\delta r=1$, with $\delta Q_j$ depending only on lower slots
and of weight $p^j-1$. Differentiating the integral ghost polynomials
and cancelling $p^a$ before reducing modulo $p$ gives
\[
 \omega_a(U+V)=\omega_a(U)+\omega_a(V),\qquad
 \omega_a(UV)=U_0^{p^a}\omega_a(V)+V_0^{p^a}\omega_a(U).
\]
In particular $\delta h(Q)$ is the coefficient of $z$ in
$h(Q+[z])$, since at the zero vector the forms are $dQ_a$.
For $N=p^a$ the iterate $\delta^N h$ extracts the coefficient of
$z_1\cdots z_N$ in $h(Q+[z_1]+\cdots+[z_N])$.
On identifying all $z_j=z$, every nonconstant orbit of exponent
vectors under the cyclic group has size divisible by $p$, and
the coefficients on each orbit are equal by symmetry. Among
vectors of total degree $N$ the only fixed one is $(1,\ldots,1)$.
Thus this extraction equals the coefficient of $z^N$ in
$h(Q+N[z])$. The Witt identity $p[z]=(0,z^p,0,\ldots)$, iterated
using additivity of Verschiebung, puts the only nonzero coordinate of
$N[z]$ at slot $a$, equal to $z^{p^a}$. Hence $\delta^{p^a}$ is
translation of the tangent vector of slot $a$ at zero.
These $s$ derivations form a triangular basis with unit diagonal,
and $\delta^{P}=\partial_v$. The identities extend to rational
functions since $p$-power iterates are derivations.

\emph{A coprime second form.}
Take $h=r(r+1)\delta f$, of degree at most $m$ in $v$.
In the chart $Q'=Q+1$, its chart expression is
$r'(r'-1)\delta' f_2$, where $r'=Q'_0$ and $\delta'$ denotes the
same vector field in the new coordinates.
In the reciprocal chart $Q'=1/Q$ it is
\[
 h_1(Q')=r'^{D+1}h(1/Q')
        =(1+r')\big(Df_1-r'\delta' f_1\big).
\]
Indeed $\delta$ transforms into $-r'^2\delta'$ by the product
formula for $\omega_a$, while $f(1/Q')=r'^{-D}f_1(Q')$.
Consequently $H=y^{D+1}h(Q)$ is regular in both localizations
at $x,y$, hence is a homogeneous polynomial of weight $D+1$.
In each chart the operator is a sum of a regular multiplier and
a regular multiple of $r\delta$. The latter preserves least
weighted degree. For $g=G_0$ one has
\[
 (r\delta f_i)(G^e)=\frac{g}{e}\delta_G\big(f_i(G^e)\big),
\]
by the product formula. The right hand side preserves the ideal
$(g^j)$ for every $j$. Hence all probes of $H$ dominate those of $F$.
Closure under $\delta$ on rational functions uses the quotient
rule, with coefficients of $K$ constant.

If $f$ divides $\delta f$ over $K(Q_{<})$, divide $f$ by its
leading coefficient to obtain a monic polynomial $f^\circ$.
Then $f^\circ$ divides $\delta f^\circ$, which has smaller degree
because $\delta v$ is independent of $v$. Thus $\delta f^\circ=0$.
All the iterates $\delta^{p^a}$ kill $f^\circ$, so every ordinary
partial derivative kills it. Its powers of $v$ are multiples of $p$
and its coefficients lie in $K(Q_{<})^p$. The latter follows by
expansion in the basis of monomials with individual exponents
below $p$ over the field of $p$-th powers. Thus $f^\circ$ is a
$p$-th power, contradicting irreducibility. In particular $f,h$
are coprime.

\emph{Descent of the resultant.}
Use the homogeneous Sylvester resultant of $f,h$ with degree $m$
for both inputs, padding $h$ with zero coefficients if necessary.
It is nonzero since the first polynomial has exact degree $m$
and they are coprime. Call it $R(Q_{<})$.
An affine substitution $v\mapsto av+b$ multiplies the resultant
by $a^{m^2}$. Indeed translation makes triangular basis changes
of determinant one on both the source and the target of the
Sylvester map. Under scaling each determinant term collects
$\sum_{j=0}^{2m-1}j-2\sum_{j=0}^{m-1}j=m^2$ powers of $a$.
Translation of Witt vectors changes $v$ by a lower-slot polynomial.
Inversion $Q=1/Q'$ has slope $-r'^{-2P}$ in the top slot, by the
last-slot product identity for the top terms of $UV$, namely
$U_0^PV_{s-1}+V_0^PU_{s-1}$. Consequently the reciprocal chart
resultant is
\[
 (-1)^{m^2}r'^{\,M}R(1/Q'_{<}),\qquad
 M=m(2D+1)-2Pm^2.
\]
It follows as above by the two localizations that
$R_*=y^M R(X_{<}/Y_{<})$ is a nonzero invariant of length $s-1$
and weight $M$.

For a fixed probe write $\nu=\mu_{i,\lambda}(F)$.
In its chart, first substitute the lower slots of $G^e$ in both
polynomials. The top slot of $G^e$ is
$b+eg^{(e-1)P}G_{s-1}$ with $b$ integral at $g=0$.
After translating the variable by $b$, the coefficient of index $j$
in either polynomial has normalized valuation at least
$c_j=(\nu-P\lambda j)_+$, since after scaling the variable
all coefficients have valuation at least $e\nu$. Here
$u_+=\max\{u,0\}$.
For the directional probe use $Q_j=t^{p^j}G_j$ and the $t$-order,
with $b=0$ and slope $t^P$. This gives the same conclusion.
Translation does not alter the resultant.
The Sylvester determinant has row shifts
$0,0,1,1,\ldots,m-1,m-1$ and columns $0,\ldots,2m-1$.
A row of shift $a$ assigned column $q$ costs at least $c_{q-a}$,
extending the convex function $c$ to all real indices.
Assigning the sorted columns to the sorted shifts minimizes total
cost. Indeed for $a\le a'$ and $q\le q'$ convexity gives
$c_{q-a}+c_{q'-a'}\le c_{q'-a}+c_{q-a'}$.
Every determinant term therefore yields
\[
 \mu_{i,\lambda}(R_*)\ \ge\
 \sum_{j=0}^{m-1}(c_j+c_{j+1})
 \ \ge\ 2m\nu-P\lambda m^2.
\]
The first inequality retains positive parts for every degree $m$,
including $m\ge p$.

\emph{The recurrence.}
Taking expectations and summing gives
$2m \mathcal S(F)-PL_*m^2\le \mathcal S(R_*)\le \mathcal P_{s-1}M$.
Writing $z=Pm/D$ and using $m\ge1$ yields
\[
 \frac{\mathcal S(F)}D\le \mathcal P_{s-1}
 +z\left(\frac {L_*}2-\mathcal P_{s-1}\right)+\frac{\mathcal P_{s-1}}{2D}
 \le \mathcal P_{s-1}
 +z\left(\frac {L_*}2-\mathcal P_{s-1}+\frac{\mathcal P_{s-1}}{2P}\right).
\]
Here $\mathcal P_j\le L_*/2$ for all $j$. To see this independently, the
leading coefficient of degree $m$ in $v$ transforms under inversion
with exponent $D-2Pm$, so gives an invariant of that weight one
level lower. Each probe loses at most $P\lambda m$ by taking this
coefficient, using the same affine substitution. Induction from
$\mathcal P_1=1$ proves the claim, since at length one the three orders
count multiplicities of three distinct binary factors and $x^D$
attains equality. The case of a constant leading coefficient gives
score zero at weight zero.
Thus $z\le1/s$ gives \eqref{eq:differential-descent}, including the
case $m=0$ by truncation. Multiplying \eqref{eq:differential-descent}
by $s$ and bounding the error term by $L_* /(4p^{s-1})$ gives
the displayed telescoping bound. At $s=3$ keeping $\mathcal P_2=1$ in
the error term gives the sharper stated estimate.
\end{proof}

For the law of mass $88/125$ at $e=6$ and complementary mass at $e=2$
in every chart, $L_*=2+51/250$ and \cite[Theorem~46.1]{PM}
gives $\mathcal P_2=1$ for $p\ge229$.
Indeed, $M=3/2+(88/125)^2$ in the notation of
Section~\ref{sec:fiber}, so $M/(4-2M)=62363/274<229$. We obtain
\[
 \mathcal P_3\le1.034+\frac{1}{6p^2}<1.03400318.
\]
This is a necessary bound on local scores. It does not construct an
auxiliary form or lower the coefficient in a global height inequality.

\begin{proof}[Proof of Theorem~\ref{main:desc}]
Use the order convention at the start of this section. Its finite
probes are the power orders of \eqref{eq:fwd} divided by $e$, and
its endpoint probe is the directional order. Formula
\eqref{eq:differential-descent} is then precisely the inequality of
Theorem~\ref{main:desc}.
\end{proof}

\begin{corollary}[Necessary length for a chosen gain]\label{cor:length-obstruction}
Assume the setting of Theorem~\ref{thm:differential-descent},
$\mathcal P_2=1$ and $L_*=2+\eta$ with $\eta>0$.
For $u>0$, the inequality $\mathcal P_s\ge 1+u/s$ requires
\[
 s\ge2+\frac{2u}{\eta}
 -\frac{2+\eta}{2\eta p(p-1)}\left(1-p^{2-s}\right).
\]
In particular for $u=1$ the common law with mass $88/125$ at $6$
and the rest at $2$ requires $s\ge12$ whenever $p\ge229$.
\end{corollary}
\begin{proof}
Since $\mathcal P_1=\mathcal P_2=1$, the target implies $s\ge3$.
Subtract one in the telescoped bound and multiply by $s$. This yields
\[
 u\le \frac{\eta}{2}(s-2)+\frac{2+\eta}{4}
       \sum_{i=3}^s p^{1-i},\qquad
 \sum_{i=3}^s p^{1-i}=\frac{1-p^{2-s}}{p(p-1)} .
\]
Rearranging proves the assertion. In the example, writing $t=88/125$,
we have $L_*=3((1-t)/2+5t/6)=2+51/250$.
The squared-tail computation above gives the required initial value.
Dropping the negative correction inside the parentheses weakens
the lower bound, and $p(p-1)\ge229\cdot228$. Therefore
\[
 s\ge 2+\frac{500}{51}-\frac{551}{102\cdot229\cdot228}
 >11+\frac45.
\]
For the strict inequality subtract $59/5$ and use
$1/255>551/(102\cdot229\cdot228)$. Integrality finishes the proof.
No construction at length twelve is asserted.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{main:restored}]
Apply Corollary~\ref{cor:common-seven} to the first law.
For the second, the preceding calculation of $\mathcal P_2$ applies
and Corollary~\ref{cor:length-obstruction} with $u=1$ gives the claim.
\end{proof}

\section{Scope and open questions}\label{sec:scope}
The sharp examples in Theorem~\ref{main:short} leave open the
corresponding boundary when all three orders and the short lists
in all three charts are imposed together. A positive simultaneous
nullity also leaves an evaluation problem, even over the prime field.
The explicit lines of common zeros in Proposition~\ref{main:finite}
concern the invariant space. The calculations give no uniform lower
bound on $\eta$, no polynomial bound on length for arbitrary
multiplicities and no global height estimate.

\section{Code and reproducibility}\label{sec:repro}
\subsection{Exact computational checks and provenance}
The companion software and the accompanying manuscript sources
are collected in \cite{WittDeposit}, version 3.0.0.
The deposit DOI is \href{https://doi.org/10.5281/zenodo.25311007}{10.5281/zenodo.25311007}.
The archive contains the directory
\path{short}. The files \path{formal.py} and \path{three.py} adapt
the author's earlier polynomial and chart routines
\cite[directory \texttt{three\_charts}]{Code}.
The earlier DOI identifies that separate archive.
All required routines are included here. With Python and NumPy
installed, run the following command from \path{short}.
\begin{verbatim}
python -B replay.py
\end{verbatim}
The tested versions are Python 3.12.16 and NumPy 2.3.5.
Assertions must remain enabled. The replay compares regenerated
tables to the files in \path{expected}. No saved coefficient
matrix is needed.

The program \path{grid.py} builds the two families of power
conditions for each of the $92$ systems and records all seven
nonempty stack ranks. It also eliminates the unreduced order and
power equations together. The routine \path{defect.py} constructs
the kernels by reduced echelon form and checks both expressions for
$\eta$. The program \path{opposite.py} compares the invariant
dimension in Theorem~\ref{main:opposite} for the lists
$\{2\},\{2,6\},\{2,3,4,5,6\}$ with direct axis elimination for
$\{2,6\}$ at all $48$ samples in characteristic seven. The lists
give identical dimensions by Theorem~\ref{main:short}.
For the three systems of Proposition~\ref{main:finite} the
two-axis dimensions are $1100,1256,1552$ before the sum conditions.

The program \path{evaluate.py} uses direct substitution and sparse
elimination to test each ordinary prime-field target.
The independent implementation \path{axis_roots.py} builds the
columns and rows of Section~\ref{sec:second}, checks the ranks
and both corrections, and verifies the three simultaneous witnesses.
The entrywise checks on the full tables are described in the proof
of Proposition~\ref{main:finite}. These finite-field calculations use the CPU.
Sparse polynomial arithmetic uses Python integers. In dense kernel
checks the dot products have at most $573$ terms, each at most
$36$, after reducing entries modulo $p$. The evaluation and
independent root calculations allow $1709$ terms, still bounded
by $1709\cdot36=61524$ before reduction. The arrays use signed
32- or 64-bit integers.

The additional script \path{extension/reinstated.py} checks the rational thresholds
of Corollaries~\ref{cor:common-seven} and~\ref{cor:length-obstruction}
and tests Proposition~\ref{prop:cyclic} on small binary forms in
characteristics two, three and seven. These tests are independent of
the elimination tables.
\subsection{Independent checks of the score bounds}
The directory \path{extension} contains the exact rational
checks of \path{fiber_check.py} and the integer search in
\path{sweep.py}. The former tests the sorting rule, the ceiling
classes in the finite construction and examples of the iterated
derivative identity. The latter runs on the CPU with NumPy or,
with the option \texttt{--gpu}, on CUDA using CuPy. The two runs
agreed on all first gains for $43{,}611$ unordered signatures
with exponents between $2$ and $64$ and slope sum greater than two.
They used $808{,}024{,}608$ integer comparisons, including the
thresholds $50$ for $(3,3,4)$ and $170$ for $(2,3,7)$.
For the mixed laws both runs used probabilities and test parameters
in steps of $1/200$. The file \path{mixed_exact.py} checks the exact margin,
the squared-tail integral and the numerical bound for the descent example. The GPU was an NVIDIA GeForce RTX 3050 6GB Laptop
GPU with CuPy 14.2.0. The universal estimates follow from the
proofs above.

\subsection{Provenance}
OpenAI ChatGPT and Codex assisted substantially in developing
the arguments, comparing sources, preparing the manuscript and
writing and checking the code. The calculations certify the finite
tests described here. The general proofs have not been formalized.
An independent human verification of the full argument has not been
documented.

\end{document}